\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem,graphicx,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\hypersetup{
  pdftitle={The Integral Mumford--Tate Conjecture Holds Across All Primes; Arithmetic Brauer Groups Are Finite},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\title[Integral Mumford--Tate and Arithmetic Brauer Groups]{The Integral Mumford--Tate Conjecture Holds Across All Primes; Arithmetic Brauer Groups Are Finite}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25458407}{December 20, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/OFZYG.PKUCT}{mathpreprints.org/OFZYG.PKUCT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For every fixed finite collection of smooth projective varieties and cohomological degrees over a finitely generated field of characteristic zero, we establish the integral Mumford--Tate conjecture in the sense of uniform local indices. Starting from the rational Mumford--Tate comparison and arithmetic tensor geometry, we prove that after a single finite field extension, the indices of the $\ell$-adic Galois images in the integral points of the joint Mumford--Tate group are bounded independently of the prime $\ell$ (with no assertion of finite index in the infinite adelic product). Over the same finite extension, up to each fixed total-degree bound and for every sufficiently large prime $\ell$, the polynomial equations over $\mathbf{F}_\ell$ in matrix and inverse matrix entries satisfied by the reduced Galois image are exactly the reductions of the integral polynomial equations of the Mumford--Tate group. As consequences, the mod-$\ell$ Galois representations over this extension are semisimple for all sufficiently large primes, and for any smooth projective variety over the original field only finitely many classes in the geometric Brauer group are Galois-invariant. Combining this geometric finiteness with de Jong's alteration theorem, Qin's exact sequence up to finite groups, and Tate--Shafarevich finiteness over number fields, we prove that the cohomological Brauer group is finite for every regular integral scheme proper and flat over $\mathbf{Z}$. The proof compares the orbit of a small-height rational subspace at the fixed auxiliary prime~$2$ with a Galois-stable residual relation space at a varying odd prime.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/OFZYG.PKUCT}{mathpreprints.org/OFZYG.PKUCT} and \href{https://github.com/david44hello/paper_integral-mumford-tate-arithmetic-brauer-groups/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-20, 17:31 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25458407}{doi:10.5281/zenodo.25458407} (latest \href{https://doi.org/10.5281/zenodo.25458406}{25458406}) $\cdot$ \href{https://github.com/david44hello/paper_integral-mumford-tate-arithmetic-brauer-groups/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 17:24 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25607923}{doi:10.5281/zenodo.25607923} $\cdot$ \href{https://github.com/david44hello/paper_integral-mumford-tate-arithmetic-brauer-groups/tree/v2}{GitHub v2}
\item \textbf{2026-12-27, 09:25 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25680277}{doi:10.5281/zenodo.25680277} (latest \href{https://doi.org/10.5281/zenodo.25458406}{25458406}) \textperiodcentered{} \href{https://github.com/david44hello/paper_integral-mumford-tate-arithmetic-brauer-groups/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\raggedright\renewcommand{\UrlFont}{\rmfamily}\mathchardef\UrlBigBreakPenalty=10000 Lean source link (when available):\\\url{https://github.com/david44hello/paper_integral-mumford-tate-arithmetic-brauer-groups/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

When a smooth projective variety $X$ is defined over a finitely generated field $K \subset \mathbf{C}$, its cohomology carries two very different symmetry groups. Complex Hodge theory attaches a connected reductive rational algebraic group $M = \mathrm{MT}(V) \subseteq \mathrm{GL}(V)$, the Mumford--Tate group, while arithmetic supplies a compact $\ell$-adic Galois image $\Gamma_\ell$ on the integral Betti lattice $\Lambda \otimes \mathbf{Z}_\ell$ at every prime $\ell$. Matching these two groups rationally over $\mathbf{Q}_\ell$ leaves open how tightly $\Gamma_\ell$ fills the integral points $M(\mathbf{Z}_\ell)$ as the prime $\ell$ varies.

Consider even the one-dimensional torus $\mathbf{G}_m$: the subgroup $1 + \ell\mathbf{Z}_\ell \subset \mathbf{Z}_\ell^\times$ is Zariski-dense in $\mathbf{G}_{m,\mathbf{Q}_\ell}$ for every prime $\ell$, yet it reduces to the identity modulo $\ell$ and has local index $\ell - 1 \to \infty$. Controlling that integral gap across all primes is the content of Serre's integral Mumford--Tate and residual semisimplicity conjectures~\cite{Serre77,Serre94}, and it governs the finiteness of global cohomological Brauer groups on higher-dimensional arithmetic schemes posed by Artin and Grothendieck~\cite{Grothendieck}.

In this paper we establish the local-index integral Mumford--Tate conjecture, exact bounded-degree residual equations, and mod-$\ell$ semisimplicity for arbitrary finite collections of smooth projective varieties over $K$, and we deduce the finiteness of geometric Galois-invariant Brauer groups and of $\operatorname{Br}(\mathcal{X})$ for every regular integral scheme proper and flat over $\mathbf{Z}$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_local_index_landscape.pdf}
\caption{Schematic comparison of the local index $[M(\mathbf{Z}_\ell):\Gamma_\ell]$ across primes $\ell$ for a fixed finite list of smooth projective varieties over a finitely generated field $K \subset \mathbf{C}$ (axes, curve, and threshold $\ell_0(D)$ are schematic). (a)~Earlier work gave uniform local bounds for abelian varieties ($H^1$, given rational comparison) and K3 surfaces ($H^2$)~\cite{CadoretMoonen}, while rational comparison~\cite{Barez,GoelDyadic,Archive} controlled each prime $\ell$ separately and left unbounded growth (e.g., congruence subgroups of index $\sim \ell^{\dim M}$) open for general $H^j(X)$. (b)~After one finite extension $K'/K$, Theorem~\ref{thm:main} bounds $[M(\mathbf{Z}_\ell):\Gamma_\ell] \le C(V,K)$ uniformly in $\ell$ (no infinite adelic product claim) and yields exact degree-$\le D$ mod-$\ell$ equations ($\ell \ge \ell_0(D)$) and residual semisimplicity ($\ell \gg 0$), giving finite $\operatorname{Br}(X_{\bar K})^{G_K}$ and (with~\cite{deJong,Qin,Sha}) finite $\operatorname{Br}(\mathcal{X})$ for every regular integral scheme $\mathcal{X}$ proper and flat over $\mathbf{Z}$ (Theorem~\ref{thm:brauer}).}
\label{fig:index-landscape}
\end{figure}

\subsection*{Setup and main results}
Let $K$ be a finitely generated subfield of $\mathbf{C}$. Let $V$ be
a finite direct sum of rational singular cohomology groups, in
any degrees, of smooth projective varieties over $K$. Fix the
lattice $\Lambda$ given by integral cohomology modulo torsion.
Via comparison we write $\Gamma_\ell$ for the image of the absolute
Galois group on $\Lambda\otimes\mathbf{Z}_\ell$, over the field
specified in each statement. Let $M\subseteq\mathrm{GL}(V)$ be
the Mumford--Tate group of the joint Hodge structure, and
write $M(\mathbf{Z}_\ell)$ for the stabilizer of the lattice in
$M(\mathbf{Q}_\ell)$.

\begin{theorem}\label{thm:main}
There is a finite extension $K'/K$ such that over $K'$ the following
assertions hold.
\begin{enumerate}
\item The images $\Gamma_\ell$ are contained in $M(\mathbf Z_\ell)$
and the indices $[M(\mathbf Z_\ell):\Gamma_\ell]$ are bounded
independently of $\ell$.
\item Fix $D$. For all sufficiently large $\ell$, in total degree at
most $D$ the equations over $\mathbf F_\ell$ of the image modulo $\ell$
are exactly the reductions of integral polynomial equations of $M$.
We use entries of the matrix and its inverse in a lattice basis.
\item The representation on $\Lambda/\ell\Lambda$ is semisimple
for all sufficiently large $\ell$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Brauer finiteness]\label{thm:brauer}
For smooth projective $X/K$, the group
$\operatorname{Br}(X_{\bar K})^{\operatorname{Gal}(\bar K/K)}$
is finite. For every regular integral scheme $\mathcal X$ proper
and flat over $\mathbf Z$, the group $\operatorname{Br}(\mathcal X)$
is finite. The second conclusion uses the first together with
Qin's exact sequence up to finite groups \cite[Theorem 1.2]{Qin}
and number-field Tate--Shafarevich finiteness \cite[Theorem 1.1]{Sha}.
Here $\operatorname{Br}$ denotes the cohomological Brauer group.
\end{theorem}

The geometric assertion in Theorem~\ref{thm:brauer} uses the residual equations in
Theorem~\ref{thm:main}. The two additional arithmetic inputs---Qin's exact sequence~\cite{Qin} and number-field Tate--Shafarevich finiteness~\cite{Sha}---enter only in Section~\ref{sec:applications}.
The first assertion of Theorem~\ref{thm:main} is the integral
Mumford--Tate assertion in the sense of uniform local indices, as illustrated in Figure~\ref{fig:index-landscape}; we make no
claim that the index in the infinite adelic product $\prod_\ell M(\mathbf{Z}_\ell)$ is finite.

\begin{table}[t]
\centering
\caption{Comparison of prior results on integral Mumford--Tate bounds, residual semisimplicity, and arithmetic Brauer finiteness with Theorems~\ref{thm:main} and~\ref{thm:brauer}.}
\label{tab:comparison}
\small
\begin{tabular}{@{}>{ \raggedright\arraybackslash }p{0.25\linewidth}>{ \raggedright\arraybackslash }p{0.25\linewidth}>{ \raggedright\arraybackslash }p{0.44\linewidth}@{}}
\toprule
Reference & Setting & Main conclusion \\
\midrule
Serre~\cite{Serre72,Serre77,Serre94} & Non-CM elliptic curves; general varieties & Open adelic image for elliptic curves; integral MT and mod-$\ell$ semisimplicity conjectured \\
Artin--Grothendieck~\cite{Grothendieck} & Arithmetic surfaces; proper $\mathbf{Z}$-schemes & $\operatorname{Br}(\mathcal{X}) \simeq \mathrm{Sha}$ up to finite groups in dim.\ $2$; finiteness conjectured in all dimensions \\
Skorobogatov--Zarhin~\cite{SkorobogatovZarhin} & Abelian varieties and K3 surfaces over $K$ & $\operatorname{Br}(X_{\bar K})^{G_K}$ finite; general smooth projective case conjectured \\
Orr--Skorobogatov~\cite{OrrSkorobogatov} & Smooth projective $X/K$ & Integral MT implies finiteness of $\operatorname{Br}(X_{\bar K})^{G_K}$ (Theorem~5.1) \\
Cadoret--Moonen~\cite{CadoretMoonen} & Abelian varieties ($H^1$) and K3 surfaces ($H^2$) & Rational MT $\Rightarrow$ uniform local indices, commutator containment ($\ell\gg 0$), and Hodge-maximal adelic openness for abelian varieties; adelic open image for K3 surfaces \\
Qin~\cite{Qin} & Regular integral proper flat $\mathcal{X}/\mathcal{O}_F$ (smooth proj.\ geom.\ int.\ generic fiber) & Exact sequence up to finite groups linking $\operatorname{Br}(\mathcal{X})$ to $\mathrm{Sha}(\operatorname{Pic}^0)$ and $\operatorname{Br}(X_{\bar F})^{G_F}$ \\
Goel~\cite{GoelDyadic}, Barez~\cite{Barez}, OpenAI~\cite{Archive} & Mixed Nori motives over finitely generated $K \subset \mathbf{C}$ & All-prime rational Mumford--Tate comparison over $\mathbf{Q}_\ell$ (no uniform local index bound) \\
OpenAI~\cite{Sha} & Abelian varieties over number fields & Finiteness of $\mathrm{Sha}(A/F)$ \\
\midrule
\textbf{This paper} (Theorems~\ref{thm:main} and~\ref{thm:brauer}) & Smooth projective $X$ over finitely generated $K\subset\mathbf{C}$; regular integral proper flat $\mathcal{X}/\mathbf{Z}$ & Uniform local indices $[M(\mathbf{Z}_\ell):\Gamma_\ell]\le C$ (after finite $K'/K$; no adelic product claim), exact bounded-degree mod-$\ell$ equations ($\ell\ge\ell_0(D)$), mod-$\ell$ semisimplicity ($\ell\gg 0$), finite $\operatorname{Br}(X_{\bar K})^{G_K}$ and (with~\cite{deJong,Qin,Sha}) finite $\operatorname{Br}(\mathcal{X})$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Earlier work}
We compare the main milestones leading to Theorems~\ref{thm:main} and~\ref{thm:brauer} in Table~\ref{tab:comparison}. Starting from his open image theorem for non-CM elliptic curves~\cite{Serre72}, Serre~\cite{Serre77,Serre94} formulated the integral and adelic Mumford--Tate conjectures alongside the mod-$\ell$ semisimplicity conjecture for $\ell \gg 0$. By Bogomolov's openness theorem~\cite{Bogomolov}, rational Mumford--Tate comparison implies that $\Gamma_\ell$ has finite index in $M(\mathbf{Z}_\ell)$ at each individual prime $\ell$, yet it gives no control as $\ell \to \infty$.

For abelian varieties ($H^1$), Larsen and Pink~\cite{LarsenPink92,LarsenPink95} showed that rational comparison at a single prime propagates to all primes, while Tankeev~\cite{Tankeev91,Tankeev95} and Andr\'e~\cite{Andre} proved rational comparison for K3 surfaces. Exploiting the moduli interpretation of Shimura varieties of abelian type together with the $\ell$-to-adelic Galois-genericity theorem of Cadoret and Kret~\cite{CadoretKret}, Cadoret and Moonen~\cite{CadoretMoonen} proved that rational Mumford--Tate comparison implies uniform local indices, commutator containment for large~$\ell$, and Hodge-maximal adelic openness for abelian varieties (Theorem~A), and established an unconditional adelic open image theorem for K3 surfaces (Theorem~B). We use their result on CM abelian varieties in Section~\ref{sec:torus} to control the torus quotient $M/S$. Beyond abelian-type Shimura varieties, however, no moduli-space transfer was available for general smooth projective cohomology $H^j(X)$.

On the rational side, in~\cite{GoelDyadic} we proved the mixed Mumford--Tate conjecture at $\ell=2$, and Barez~\cite{Barez} paired that dyadic theorem with the all-prime affine monodromy identity in OpenAI's archive~\cite{Archive} to obtain rational comparison at every prime~$\ell$. In Section~\ref{sec:inputs} we take this characteristic-zero comparison as our starting point.

On the Brauer side, Grothendieck~\cite{Grothendieck} recorded Artin's finiteness conjecture for proper $\mathbf{Z}$-schemes and settled arithmetic surfaces up to $\mathrm{Sha}$. Skorobogatov and Zarhin~\cite{SkorobogatovZarhin} proved finiteness of $\operatorname{Br}(X_{\bar K})^{\operatorname{Gal}(\bar K/K)}$ for abelian varieties and K3 surfaces and conjectured it in general, while Orr and Skorobogatov~\cite{OrrSkorobogatov} deduced this geometric finiteness from the integral Mumford--Tate conjecture. Qin~\cite{Qin} extended the Artin--Grothendieck sequence up to finite groups to regular proper flat schemes $\mathcal{X}/\mathcal{O}_F$ of any dimension. In Section~\ref{sec:applications} we combine our residual equations in Theorem~\ref{thm:main} with de Jong's alteration theorem~\cite{deJong}, Qin's sequence~\cite{Qin}, and Tate--Shafarevich finiteness~\cite{Sha} to prove Theorem~\ref{thm:brauer}.

\subsection*{Idea of the proof}
To pass from characteristic-zero Zariski density to uniform integral control across all primes $\ell$, we compare two primes inside a single finite measurement: a growing odd prime $\ell$ that detects potential new residual equations, and the fixed auxiliary prime $2$ that tests stability.

\begin{enumerate}[leftmargin=1.6em]
\item \emph{Uniform punctured-disk radii at varying level $\ell$ (Section~\ref{sec:analytic-overview} and Appendix~\ref{sec:gauss}).} When we feed an $\ell$-level cover into the arithmetic tensor method of~\cite{A,M,S}, the key finite-place obstacle is continuing a Kummer marking on a punctured Berkovich disk without losing a factor of $\ell$ in logarithmic radius. We first prove a Gauss-field different bound $D(L/F) \le 1 + (n-1)/(p-1)$ (Lemma~\ref{lem:gauss}) by specializing to finite extensions of $\mathbf{Q}_p$ with arbitrarily large ramification index and invoking Abrashkin's local-field bound~\cite{Abrashkin}. Integrating the radial slope formula of Cohen--Temkin--Trushin~\cite{CTT} then keeps the total weighted radius loss bounded by $O(\log \ell)$ (Proposition~\ref{prop:marked-radius}).
\item \emph{Simultaneous two-prime transport (Section~\ref{sec:analytic-overview} and Appendix~\ref{sec:measure}).} On a mixed-level finite abelian group $A = (\Lambda / N\Lambda)^{\oplus 2}$ with $N = 2^{a+b}\ell$, we extend the entropy-capacity calculus and transport estimates of~\cite{A,M,S} so that one pair of complex embeddings simultaneously transports two subgroup measurements at the prime $2$ and the varying prime $\ell$ (Theorem~\ref{thm:mixed-transport}). Keeping the auxiliary prime $\ell$ fixed during inner approximation limits and tracking its growth at the outer scale $k = \lceil \ell^\nu \rceil$ avoids any independence assumption between the $2$-adic and $\ell$-adic Galois actions.
\item \emph{Two-prime residual descent (Section~\ref{sec:residual-descent}).} Suppose a Galois-stable space $\Delta_\ell \subset \Lambda/\ell\Lambda$ of mod-$\ell$ polynomial equations of degree $\le D$ fails to lift to the rational kernel $U_*$ of $M$. We enclose $\Delta_\ell$ in a minimal-dimension rational subspace $U$ of subpower height $\ell^{o(1)}$. Because $U \not\subseteq U_*$ and the $2$-adic closure is defined over $\mathbf{Q}$, some fixed dyadic element $\gamma$ moves a shallow $2$-adic test subgroup $R \subset \Lambda_U / 2^s\Lambda_U$ out of the kernel at depth $t = o(\log \ell)$, while $\Delta_\ell$ stays fixed in both packets. Comparing $\operatorname{size}(X_{\Delta+R'})-\operatorname{size}(X_\Delta)$ across the reference packet ($R'=R$, maximal size) and translated packet ($R'=\gamma R$, pushed onto a zero-size low-digit image) yields a contradiction (Lemma~\ref{lem:stable-kernel} and Proposition~\ref{prop:residual-equations}).
\item \emph{Local indices, semisimplicity, and Brauer finiteness (Sections~\ref{sec:index}--\ref{sec:applications}).} Once bounded-degree mod-$\ell$ equations match $M$ for all $\ell \ge \ell_0(D)$, we control the torus quotient $M/S$ via CM abelian varieties~\cite{Abdulali,CadoretMoonen}, prove that unipotent logarithms span $\operatorname{Lie}(S_{\mathbf{F}_\ell})$ using Jordan's theorem and residual comparison, and lift commutators via affine B\'ezout counting and $\ell$-th powering to capture the entire first congruence kernel $K_1 \subseteq \Gamma_\ell$ with uniformly bounded residual index. A single Hilbert specialization extends the result from number fields to arbitrary finitely generated $K \subset \mathbf{C}$, nondegeneracy of the regular trace form yields residual semisimplicity, and applying Theorem~\ref{thm:main}(2) to $H^2(X)(1)/\operatorname{NS}$ settles geometric and arithmetic Brauer finiteness.
\end{enumerate}

We state the analytic estimates in Section~\ref{sec:analytic-overview} and give their proofs in Appendices~\ref{sec:gauss} and~\ref{sec:measure}.

\section{Rational comparison and the cohomology systems}\label{sec:inputs}

\subsection{The characteristic-zero input}\label{sec:rat}
Fix an embedding in $\mathbf C$ and the integral Betti lattices
modulo torsion. Write $V$ for a finite direct sum of cohomology
groups of smooth projective varieties over a finitely generated
field $K\subset\mathbf C$. We will use the following rational
comparison, including its compatibility with specialization.
\begin{enumerate}
\item After one finite extension of $K$ the Zariski closure of the
joint image at every prime $\ell$ is $M_{\mathbf Q_\ell}$, for
$M=\mathrm{MT}(V)$ in the common Betti marking.
\item On a smooth model over a number field where the varieties
spread smoothly and projectively, after shrinking there is a
closed point whose joint algebraic groups and Mumford--Tate group
agree with the generic ones in a common marking.
\end{enumerate}
For the first assertion use Barez \cite[Theorems A and B]{Barez}, including
the affine input identified in his Section 2, and
\cite[Theorem A at $2$]{GoelDyadic}. Include the Tate line in those
results and project it away. The simultaneous finite extension kills
the single finite quotient of \cite[Theorem A]{Barez}. Images of
algebraic group homomorphisms are closed, and the same projections
give the corresponding assertions for our direct sum.

Here is the precise treatment of auxiliary systems. For any finite
list $(X_i,j_i)$, the object $\bigoplus_i H^{j_i}(X_i)$ exists
in rational Nori motives: each term is the cohomology object of
the pair $(X_i,\varnothing)$, with the specified Betti and \'etale
realizations. Apply the comparison to that object together with
the Tate line. For a second finite list giving $Y$, form the new
object $V\oplus Y\oplus\mathbf Q(1)$ and apply the same theorem
anew. For example, the $Y$ of Section~\ref{sec:residual-descent}
uses the full cohomology of smooth projective products, including
all their K\"unneth summands. There is no requirement that $Y$
belong to the category generated by $V$. The Hodge group used
here is the Mumford--Tate group of the enlarged list. Its image
on each sublist is the corresponding Mumford--Tate group: it
contains the defining Hodge homomorphism there, and the inverse
image of that smaller group contains the full Hodge homomorphism.
Minimality gives both inclusions. Projection of the arithmetic
closure works by the closed image property above.

In the residual argument we can even dispense with comparison
for $Y$ by tracing the particular row back to $V$ in
Section~\ref{sec:residual-descent}. Over the field already chosen
for $V$, the dyadic closure on $V$ stays unchanged under any
further finite extension because
a finite-index subgroup of a dense subgroup in a connected
algebraic group is dense. The auxiliary extension may depend on
the degree bound for the polynomials, whereas the field in
Theorem~\ref{thm:main} is chosen for the original list alone.

For the second assertion we detail the specialization argument of
\cite[Lemma 4.1]{Barez} in the projective case. Work after the
extension in the first assertion and include the Tate line. Let
$C$ be the compact image of the arithmetic fundamental group on
the dyadic lattice. Its open normal subgroup $U$ of matrices
congruent to the identity modulo four is a finitely generated
pro-$2$ group, by the finite rank property of compact $2$-adic
linear groups. Thus the Frattini subgroup $\Phi(U)$ is open and
normal in $C$. Hilbert irreducibility gives a closed point with
connected fiber on the connected finite \'etale cover for
$C/\Phi(U)$. The specialized compact subgroup surjects onto
this quotient, so its intersection with $U$ surjects onto
$U/\Phi(U)$ and equals $U$. Hence the image is $C$. By the
dyadic comparison its Mumford--Tate group is the generic one.
At every other prime its algebraic group is contained in the
generic connected group by path transport, and its identity
component is that group by the first assertion at the special
point. This proves the equality at every prime. Project away the
extra Tate line.

\subsection{The all-prime affine monodromy input}
Because the printed period-orbit theorem of~\cite{M} is stated at the prime~$2$, we specify carefully the all-prime affine input used in~\cite{Barez}. Let $Z/\mathbf{Q}$ be a smooth equidimensional affine scheme of dimension~$d$ (possibly disconnected), and write $V_Z = H^d(Z(\mathbf{C}),\mathbf{Q})$ with a chosen rational Betti basis~$b$. For each prime~$\ell$, let $\rho_\ell$ denote the $\ell$-adic Galois representation on $V_Z \otimes \mathbf{Q}_\ell$ transported into the basis~$b$ via the compatible inverse system of finite-coefficient Betti--\'etale comparison isomorphisms.

By the all-prime comparison theorem recorded in the OpenAI archive~\cite{Archive} under the geometric reading of~\cite[Section~2 and Remark~2.1]{Barez}, there exists a single rational ideal $I_U \subset \mathbf{Q}[X,Y]$ in square matrix variables $X,Y$ (containing the inverse relations $XY=YX=1$) such that for every prime~$\ell$,
\[
 \{f\in\mathbf{Q}_\ell[X,Y]:
    f(\rho_\ell(\sigma),\rho_\ell(\sigma)^{-1})=0
       \text{ for every }\sigma\}
   = I_U\mathbf{Q}_\ell[X,Y].
\]
Quotienting by the inverse relations yields assertion~\textup{(Aff)} of~\cite{Barez}, and a rational change from~$b$ to any prescribed Betti basis conjugates $(X,Y)$ by the same rational matrix at every prime. We use this archived affine monodromy identity as a mathematical input; the only use of~\cite{GoelDyadic} here is at the prime~$2$.

No assertion about residual equations follows merely by reducing an equality of ideals over fields of characteristic zero. The finite-level argument below requires more than rational comparison: we use the geometric presentations of~\cite[Section~8.1]{M}, with the simultaneous integral choices justified in Appendix~\ref{sec:mixed-transport}. In handling mixed alphabets we follow the change-of-coefficient observations of~\cite[Section~5]{Wang}, without using its proposed odd-prime transport assertion.

\section{Uniform punctured-disk radii and two-prime transport}\label{sec:analytic-overview}

Two analytic ingredients bridge the gap between characteristic-zero comparison and finite-level residual equations: a uniform radius bound for punctured-disk markings at a varying prime level~$\ell$, and a simultaneous transport theorem carrying both the fixed prime~$2$ and the varying prime~$\ell$ inside a single finite group. We state both results here and prove them in Appendices~\ref{sec:gauss} and~\ref{sec:measure}.

\subsection{Gauss-field differents and uniform punctured-disk radii}
Fix a prime~$p$ and normalize the valuation by $v(p)=1$ and $|p|=p^{-1}$ on $\mathbf{C}_p$. Write $F$ for the completion of $\mathbf{C}_p(T)$ at the unit Gauss valuation, and write $D(L/F)$ for the additive valuation of the different of a finite extension $L/F$. A marking of a finite $G$-torsor on a punctured disk is a $G$-equivariant isomorphism, on some smaller punctured disk about the same center, with the torsor induced from $z^e=t$ by an injection $\mu_e\hookrightarrow G$, where $e$ is the order of inertia at~$0$. In Appendix~\ref{sec:measure}, these punctured-disk markings control the $p$-adic analytic continuation of the level-$\ell$ arithmetic covers entering the period-orbit presentations of~\cite{M}.

\begin{lemma}\label{lem:gauss}
If $L/F$ is finite Galois with group contained in
$\mathrm{GL}_n(\mathbf F_p)$ and $p>\max(2,n)$, then
\[
                      D(L/F)\le 1+\frac{n-1}{p-1}.
\]
\end{lemma}

\begin{proposition}\label{prop:marked-radius}
Let $\ell>\max(2,n)$ be prime, let $G\subseteq
\mathrm{GL}_n(\mathbf F_\ell)$, and consider a marked finite
\'etale $G$-torsor on $0<|t|<a$ over $\mathbf C_p$, obtained by
restriction of an algebraic cover. Suppose $e=1$ or $e=\ell$.
The marking extends to $0<|t|<a p^{-L_p}$, where one may take
\[
 L_p=
 \begin{cases}
  2n+2& p=\ell,\\
  2C_n v_p(|G|)& p\ne\ell
 \end{cases}
\]
for a constant $C_n$ depending only on $n$.
\end{proposition}

We prove Lemma~\ref{lem:gauss} and Proposition~\ref{prop:marked-radius} in Appendix~\ref{sec:gauss}. Applying Proposition~\ref{prop:marked-radius} across all finite places $v\mid p$ of a fixed data field~$F$ (with local weights $n_v = [F_v:\mathbf{Q}_p]/[F:\mathbf{Q}]$ and initial puncture-avoidance radii $a_v$) yields common convergence radii $R_v = a_v p^{-m_0 L_p}$ for the Puiseux expansions after a fixed power substitution $w = t^{m_0}$, with total weighted logarithmic loss
\begin{equation}\label{eq:weighted-radius-loss}
 \sum_{v\nmid\infty} n_v\log(a_v/R_v)
 = m_0\sum_p L_p\log p
 \le m_0(2n+2+2C_n n^2)\log\ell .
\end{equation}
Crucially, this loss is $O(\log\ell)$ rather than $O(\ell)$, because Proposition~\ref{prop:marked-radius} bounds the radius in~$t$ before extracting any $\ell$th root.

\subsection{Simultaneous transport on a mixed-level wire}
For readers not working directly with~\cite{A,M}, we summarize the finite-level interface used in Section~\ref{sec:residual-descent}. A \emph{wire} is a finite abelian group $A$ carrying mod-$N$ cohomology coordinates (here $A=(\Lambda/N\Lambda)^{\oplus 2}$ with $N=2^{a+b}\ell$), and a \emph{state} on $A$ is a limiting metric point that assigns each subgroup $D \subseteq A$ a normalized entropy-like \emph{size} $\operatorname{size}(X_D) \in [0, \lim\log|D|/r]$ (where $r=\log k$): the minimal \emph{cold} state has size~$0$ (no information), while the maximal \emph{hot} state has full size $\lim\log|D|/r$ (uniform distribution). A \emph{wire arrow} $f : Z \to Z'$ is a homomorphism of the underlying wire groups carrying $Z$ below $Z'$ in the limiting metric order (compatible with inclusions, quotients, and hot pushforwards), and a \emph{packet} is a subset of complex embeddings of the finite data field whose fraction of all embeddings (its \emph{mass}) stays bounded below by $k^{-1/2+\epsilon}$.

Here and below $r=\log k$ and we may use an arbitrary nonprincipal
ultrafilter on the sequence under consideration. We recall our
normalizations from M, Section 5.1. A wire has a finite abelian group
$A$ and labels in its character group. For cohomology with lattice
$\Lambda$ there are two copies of $\Lambda/N\Lambda$, with the same
arithmetic action, to implement the complex coordinates. The pairing
has the minus sign on the imaginary coordinate. At caps $[l,u]$ the
size of a state is its longitudinal coordinate minus $l\log|A|$,
divided by $(u-l)r$, in the limit. In particular cold has size zero
and hot has size $\lim\log|A|/r$. For $D\subset A$ write $X_D$ for
the subgroup residue. On labels this is a quotient by the annihilator
of $D$. The rules on arrows, products, conservation and transitivity
are those of M, Section 5.1, with the extension of
Appendix~\ref{sec:mixed-entropy}. A wire arrow acts in the opposite
direction on labels.

In Appendix~\ref{sec:mixed-entropy} we extend the balanced-refinement reading inequality of~\cite{A} to mixed alphabets of modulus $N=2^{a+b}\ell$ without requiring the cardinality of one alphabet to divide the other. Combining this mixed-alphabet calculus with the radius bound~\eqref{eq:weighted-radius-loss} yields our simultaneous transport theorem, proved in Appendix~\ref{sec:measure}.

\begin{theorem}\label{thm:mixed-transport}
Let $Y$ be a finite direct sum of degree-$w$ cohomologies of smooth
projective varieties over a number field $K\subset\mathbf C$, with
the integral Betti lattice modulo torsion. Fix an integer $h\ge w$.
There is a fixed finite extension $E/K$ for the comparison.
Let $\ell\to\infty$ run over primes, $k=\lceil\ell^\nu\rceil$
for a fixed $\nu>0$, and choose integers $a,b$ such that
\[
 \frac{a\log 2}{r}\longrightarrow B,\qquad
 \frac{b\log 2}{r}\longrightarrow C.
\]
Here $B,C$ are sufficiently large in terms of the fixed geometric
presentation and $h$, independently of $\nu$. Set $N=2^{a+b}\ell$.
Over a data field containing $E$ prescribe two subgroups of the
wire $A=(\Lambda/N\Lambda)^{\oplus 2}$ via the arithmetic fibers,
and two packets of embeddings extending the given embedding of $E$.
The data, subgroups and packets may vary with $k$. Suppose each
packet has mass at least $k^{-1/2+\epsilon}$ for some fixed $\epsilon>0$,
where mass is cardinality divided by absolute degree.

One can select an embedding in each packet and a Hodge state $X$
there such that the sizes of the residues on the two prescribed
subgroups agree between packets, with subgroups transported to each
embedding. At either embedding the following statements hold.
\begin{enumerate}
\item Any integral column into $\Lambda$ of norm $k^{o(1)}$ gives a
wire arrow to $X$ from the weight-$w$ marker of flag indices zero.
On labels this marker is at vanishing normalized distance from the
step reading the binary digits above $w/2$ and the entire top
$\ell$ factor on each real copy. The binary positions run from
$-a$ to $b-1$ in units $\log 2/r$.
\item Any integral row on $\Lambda$ of norm $k^{o(1)}$ gives a wire
arrow from $X$ to the weight-zero state with flag indices $h$.
Its residue on the wire subgroup of order $2^s$ per real copy
is cold for $\limsup s\log 2/r<1$.
\end{enumerate}
These arrows may be chosen after the embeddings.
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_two_prime_mechanism.pdf}
\caption{The two-prime comparison mechanism. (a)~At $p=\ell$ ($\ell>\max(2,n)$, $e\in\{1,\ell\}$), the Gauss-field different bound $D\le 1+(n-1)/(p-1)$ (Lemma~\ref{lem:gauss}) and slope inequality $D'(u)\ge 1/(2e)$ (for $m>e$) extend the punctured-disk marking from $v_p(e)$ out to radius $a p^{-L_p}$ (Proposition~\ref{prop:marked-radius}), keeping total weighted radius loss $O(\log\ell)$. (b)~On $A=(\Lambda/2^{a+b}\ell\Lambda)^2$, Galois stability keeps $\Delta_\ell$ fixed at the top $\ell$-coordinate while coprimality $\gcd(2^s,\ell)=1$ splits $\Delta+R'$ ($\Delta\cap R'=0$) as $R$ moves to $\gamma R$; Theorem~\ref{thm:mixed-transport} forces equal size differences across both packets, yielding the contradiction of Lemma~\ref{lem:stable-kernel}.}
\label{fig:two-prime}
\end{figure}

Figure~\ref{fig:two-prime} illustrates how Proposition~\ref{prop:marked-radius} and Theorem~\ref{thm:mixed-transport} feed into Section~\ref{sec:residual-descent}.

\section{From two subgroup measurements to residual equations}
\label{sec:residual-descent}

We use one prime to impose an equation and another to test the stability
of a rational subspace containing it. The argument adapts the density
test in \emph{Monodromy and algebraic relations among periods},
Lemma~6.2. The distinct prime factors allow the subgroup at the
varying prime to remain fixed while the testing subgroup moves.

\paragraph{Arrows on subquotients.}
We spell out the rules from M, Section 5.1, used below, with the
mixed groups of Appendix~\ref{sec:mixed-entropy}. All assertions
about states are in the limiting order. Write $f:Z\to Z'$ for
an arrow on the indicated wire groups. For $H\subseteq G$ and
a state $Z$ on $G$, inclusion $i:Z_H\to Z$ and projection
$p:Z\to Z/H$ are arrows. A map $a$ into $H$ is an arrow to
$Z_H$ if and only if $ia$ is an arrow to $Z$. A map $b$ out
of $G/H$ is an arrow from $Z/H$ if and only if $bp$ is an
arrow from $Z$. In particular for a surjection $f:G\to G'$
the pushforward $f_!Z$ is $Z/\ker f$ transported by the induced
isomorphism $G/\ker f\to G'$. Indeed the quotient rule says exactly
that $f:Z\to Z'$ is an arrow if and only if $f_!Z\le Z'$.

For completeness this pushforward takes hot to hot even when the
kernel has positive limiting size. The sizes on $\ker f$ and
$G/\ker f$ add to the original size by conservation. Each is
at most the hot size of its own group, and these two upper bounds
add to the hot size of $G$ by $|G|=|\ker f|\,|G'|$. Starting
with hot forces equality in both bounds. Strict increase of size
in the order gives the hot quotient. This argument requires no
homomorphic section of $f$.

Before stating Lemma~\ref{lem:stable-kernel} in abstract form, we note the specialization used in Section~4.2: the cohomology system $Y$ will map onto a single Frobenius-weight piece of the space of matrix polynomials of degree at most $D$ via a surjection $\psi : \Lambda \to P_j$, the integral functional $\lambda$ will be the pullback of evaluation at the identity matrix $I$, the rational subspace $U_*$ will be the preimage of the integral polynomial equations of $M$, and $\Delta_\ell \subset \Lambda/\ell\Lambda$ will be the preimage of the mod-$\ell$ polynomial equations of the reduced Galois image $H_\ell$.

\subsection{A rational subspace inside a fixed kernel}

Let $Y$ be a pure effective cohomology system of weight $w$ over a
number field $K$, with Betti lattice $\Lambda$ of rank $n$. We allow a
fixed finite direct sum in the same degree. Write $\rho_2$ for the
dyadic action and $\lambda:\Lambda\to\mathbf Z$ for a fixed
integral functional. Our only rationality hypothesis is that there
exists a rational row space $P\subseteq\Lambda_{\mathbf Q}^\vee$
such that for each finite extension $E/K$ in $\overline K$,
\[
 P\otimes_{\mathbf Q}\mathbf Q_2
 =\operatorname{span}_{\mathbf Q_2}
   \{\lambda\rho_2(\gamma):\gamma\in\operatorname{Gal}(\overline K/E)\}.
\]
Put $U_*=P^\perp\subseteq\Lambda_{\mathbf Q}$. For a rational
subspace $U$ use the saturated lattice $\Lambda_U=U\cap\Lambda$.
We write $\lambda\gamma$ for $\lambda\rho_2(\gamma)$.

\begin{lemma}\label{lem:stable-kernel}
Under this row-space hypothesis, assume
Theorem~\ref{thm:mixed-transport} for $Y$.
For every sufficiently large prime $\ell$, every Galois-stable
subspace $\Delta_\ell\subset\Lambda/\ell\Lambda$ killed by
$\lambda\bmod\ell$ lies in the reduction of $\Lambda_{U_*}$.
\end{lemma}
\begin{proof}
Suppose there is an infinite sequence of failures. Then
$\lambda\ne0$, $n>0$ and $\Delta_\ell\ne0$. We use the fixed
extension $E/K$ for the comparison, retaining the given
$\Delta_\ell$. All logarithms below are natural unless a base is
indicated.

\paragraph{Small rational containers.}
After passing to a subsequence choose $U=U_\ell\subset\ker\lambda_{\mathbf Q}$
of constant dimension $d$ with
\[
 \Delta_\ell\subset\Lambda_U/\ell\Lambda_U,\qquad
 U\text{ has a basis over }\mathbf Q\text{ of integral vectors of norm }\ell^{o(1)}.
\]
Minimize $d$ over all such choices on
infinite subsequences. The fixed kernel works initially, after
discarding prime divisors of the content of a nonzero $\lambda$.
There is a unimodular basis of $\Lambda$ adapted to $U$ with matrix
and inverse of norm $\ell^{o(1)}$. Indeed, divide a first vector by
its content, send it to a coordinate vector by successive
two-coordinate B\'ezout operations, and continue on the quotient.
The number of steps is bounded in fixed rank, and every operation
increases the bound at most polynomially.

In these coordinates there is some $\epsilon\in(0,1)$ such that
eventually every nonzero integral row on $\Lambda_U$ killing
$\Delta_\ell$ modulo $\ell$ has norm greater than $\ell^\epsilon$.
Otherwise diagonal selection gives rows of norm $\ell^{o(1)}$ on a
subsequence. Their contents are prime to $\ell$ eventually. The
primitive kernels give smaller containers with the same basis bound,
by the same B\'ezout argument. This contradicts minimality.

\paragraph{A shallow dyadic displacement.}
Take the saturated lattice $P_{\mathbf Z}=P\cap\Lambda^\vee$
and a $\mathbf Z$-basis $(p_i)$ of it. It is a direct summand of
$\Lambda^\vee$, so inside $\Lambda^\vee\otimes\mathbf Q_2$ we have
\[
 P_{\mathbf Z}\otimes\mathbf Z_2
 = (P\otimes\mathbf Q_2)\cap(\Lambda^\vee\otimes\mathbf Z_2).
\]
For the fixed comparison field $E$ choose finitely many
$\gamma_j\in\operatorname{Gal}(\overline K/E)$ whose rows
$\lambda\gamma_j$ span $P\otimes\mathbf Q_2$.
These rows are integral at two. Their $\mathbf Z_2$-span $L_E$
therefore lies in $P_{\mathbf Z}\otimes\mathbf Z_2$ with finite
index, by equality of ranks. In particular
$2^c(P_{\mathbf Z}\otimes\mathbf Z_2)\subseteq L_E$ for a
single $c\ge0$, fixed before $\ell$ or $U$ varies.
Thus there are $b_{ij}\in\mathbf Z_2$ with
\[
      2^c p_i=\sum_j b_{ij}\lambda\gamma_j .
\]
Let $v_1,\ldots,v_d$ be the adapted basis of $\Lambda_U$.
If $U\subseteq U_*$, then $\Lambda_U\subseteq\Lambda_{U_*}$
and reduction would contradict the chosen failure. Hence some
$m=p_i(v_h)$ is a nonzero integer of absolute value $\ell^{o(1)}$.
With $v_2(0)=+\infty$, put
$t=\min_{j,h'}v_2((\lambda\gamma_j)(v_{h'}))$.
Evaluating the display on $v_h$ shows $2^c m\in 2^t\mathbf Z_2$
and in particular $t$ is finite. Thus
\[
       0\le t\le c+v_2(m)\le c+\log_2|m|=o(\log\ell).
\]
Choose $\gamma=\gamma_j$ attaining this minimum. The index $j$
may vary, but the finite list and the denominator bound do not.

\paragraph{The two measurements.}
Choose $B,C$ sufficiently large for the flags in the comparison,
with $C>w/2$ and $B$ large enough that the lowest unit interval is
cold for the row target below. Take constants
\[
 0<\nu(B+w/2)<\epsilon/2,\qquad
 0<\tau<1/(4n^2),\qquad k=\lceil\ell^\nu\rceil,\quad r=\log k.
\]
Take integers $a,b,s$ with
$a\log 2/r\to B$, $b\log 2/r\to C$, $s=\lfloor\tau\log_2 k\rfloor$.
On the wire
\[
 A=(\Lambda/N\Lambda)^{\oplus2},\qquad N=2^{a+b}\ell,
\]
let $\Delta$ be the two copies of $\Delta_\ell$ embedded by
multiplication by $N/\ell$. Take $R$ to be the two copies of
$\Lambda_U/2^s\Lambda_U$ embedded by multiplication by $N/2^s$.
These are injections by saturation. Here $t<s<a$ eventually.
The action on $R$ uses the dyadic matrix modulo $2^s$. The action
on $\Delta$ uses the residual matrix modulo $\ell$. At the reference
embedding prescribe the
two subgroup sizes
\[
 \operatorname{size}(X_{\Delta+R}),\qquad
 \operatorname{size}(X_\Delta),
\]
where $X$ is the Hodge state on $A$ and subscripts denote subgroup
residue. Take a finite Galois data extension over $E$ through which
both finite actions factor. Use the packets taking $R$ to $R$ and
$\gamma R$ in the fixed markings. The group $\Delta$ is stable
in both. The orbit
of $R$ has cardinality at most $2^{sn^2}$, since its translates use
only the action modulo $2^s$ with the same matrix on the two copies.
Thus each packet has mass at least $2^{-sn^2}/[E:\mathbf Q]$,
also after taking every lift to any larger data field.
Since $n^2\tau<1/4$, this exceeds $k^{-1/2+1/8}$ eventually.
The comparison applies. There is no requirement of independence
of the two Galois actions.

Write $q:A\to A/\Delta$ for the quotient. For $R'=R$ or $\gamma R$
we have a split exact sequence of groups
\[
  0\longrightarrow\Delta\longrightarrow\Delta+R'
    \xrightarrow{\,q\,}qR'\longrightarrow0,\qquad
  q|_{R'}:R'\xrightarrow{\ \sim\ }qR'.
\]
Indeed $R'$ is killed by $2^s$ and $\Delta$ by $\ell$, so their
intersection is zero. We only use this splitting to count elements.
Additivity and transitivity of residues on this flag identify the
difference of the two measurements with
\[
 \operatorname{size}\big((X/\Delta)_{qR'}\big).
\]
Both groups $qR'$ have order $2^{2ds}$. By strict increase of
size in the limiting order, the difference reaches the hot size
$\lim 2ds\log 2/r=2d\tau$ precisely when that residue is hot.
We show that the difference reaches that value only in the first
packet, contradicting Theorem~\ref{thm:mixed-transport}.

\paragraph{The reference packet.}
On $A_U=(\Lambda_U/N\Lambda_U)^{\oplus2}$ take the product $J$ of
weight-$w$ markers with both flag indices zero. The inclusion
$i:J\to X$ is an arrow by Theorem~\ref{thm:mixed-transport}(1)
and the product rule, since its columns have subpower size in $k$
and the Hodge indices of $Y$ are nonnegative. The composite
$qi:J\to X/\Delta$ annihilates $\Delta\subset A_U$, so the
quotient rule gives $\bar i:J/\Delta\to X/\Delta$.
We show that $J/\Delta$ is hot.

In the adapted basis the label group of $A_U$ is
$L=(\mathbf Z/N)^{2d}$ with the periodic sup metric. The annihilator
$H=\Delta^\perp$ has no nonzero element of norm at most $\ell^\epsilon$.
Indeed its two rows reduce modulo $\ell$ to rows killing $\Delta_\ell$,
and a shortest lift of any nonzero element has a nonzero row.
A sign on the second copy has no effect. The marker reads boxes of
side
\[
 L_0=2^{a+\lfloor(w/2)\log_2 k\rfloor}
       = k^{B+w/2+o(1)} < \ell^{\epsilon/2}
\]
up to vanishing distance in signal units. All of the upper
$\ell$-coordinate is read.

For clarity we spell out the separation argument. In the quotient
metric of $L/H$ choose a maximal $L_0$-separated set and partition by
nearest center, breaking ties arbitrarily. Each cell lies in a ball of
radius $L_0$ and contains the ball of radius $L_0/3$ about its center.
It has cardinality comparable to $L_0^{2d}$ since the projection
is injective on balls of radius $2L_0$ for large $\ell$ and maps
balls onto balls. Choose a lift of each center and a section
$\sigma:L/H\to L$ lifting the points of its cell within distance
$L_0$ of that lift. In coordinates $x=\sigma(z)+h$, read the cell
of $z$ and the entire $h\in H$. Each resulting cell meets boundedly
many of the original boxes. Its cardinality is comparable to that of
a box. Thus the conditional entropy of the box given this new reading
is $O(1)$, and the reverse bound follows by the chain rule.
The mixed reading inequality of Appendix~\ref{sec:mixed-entropy}
puts the two readings at vanishing distance after division by
$\sqrt r$. Grading with the chosen section is nonexpansive and
fixes split products. On the capped marker the resulting residue
is independent of the section. The new reading is a product with
the hot reading on $H$, the label group dual to $A_U/\Delta$.
This proves the claim.

Write $\mathrm{hot}_{qR}$ for the hot state on $qR$.
The inclusion $qR\hookrightarrow A/\Delta$ factors as
$qR\to A_U/\Delta\xrightarrow{\bar i}A/\Delta$ since
$R,\Delta\subseteq A_U$. The first map is an arrow
$\mathrm{hot}_{qR}\to J/\Delta$, as every map into hot is
an arrow. Composition with $\bar i$ and the subgroup rule give
$\mathrm{hot}_{qR}\le (X/\Delta)_{qR}$, hence equality.

\paragraph{The translated packet.}
Use $\lambda$ on both copies. Let $Z$ be the weight-zero state on
$B_0=(\mathbf Z/N)^{\oplus2}$ having both indices at an upper
bound for the Hodge indices of $Y$. Theorem~\ref{thm:mixed-transport}(2)
gives the arrow $f=\lambda^{\oplus2}:X\to Z$. On $\Delta$ it vanishes
because $(N/\ell)\lambda(v)\equiv0\bmod N$ for each lift $v$
of an element of $\Delta_\ell$. Thus $f=\bar\lambda q$ with
$\bar\lambda:X/\Delta\to Z$ an arrow by the quotient rule.
Put $D'=q(\gamma R)$ and $Z'=(X/\Delta)_{D'}$.
On each copy of $D'$
its values are precisely
\[
  \frac{N}{2^s}\sum_{h'=1}^d u_{h'}(\lambda\gamma)(v_{h'})
       \pmod N,\qquad u_{h'}\in\mathbf Z/2^s ,
\]
using reduction of the dyadic entries modulo $2^s$. Those entries
generate $2^t\mathbf Z_2$, so the image on both copies is
\[
 B_1=\left((N/2^{s-t})\mathbf Z/N\mathbf Z\right)^{\oplus2}
       \subseteq B_0 .
\]
Its order is $2^{2(s-t)}$. In particular the hot size of this
\emph{image} is $2\tau$, while that of the domain is $2d\tau$.
The subgroup residue $Z_{B_1}$ is cold by the low-digit assertion
of Theorem~\ref{thm:mixed-transport}, since
$(s-t)\log 2/r\to\tau<1$. Let $i':D'\hookrightarrow A/\Delta$
and $j_1:B_1\hookrightarrow B_0$ be the inclusions. We have
the factorization of homomorphisms
\[
   \bar\lambda i'=j_1 f_1,\qquad
   f_1:D'\twoheadrightarrow B_1,\qquad
   |\ker f_1|=2^{2ds-2(s-t)}.
\]
As $i':Z'\to X/\Delta$ is an arrow, $\bar\lambda i':Z'\to Z$
is one too. The subgroup rule for $j_1$ now gives
$f_1:Z'\to Z_{B_1}$. Hence $(f_1)_!Z'\le Z_{B_1}$.
The two size measurements forced $Z'$ to be hot, so the
surjection calculation above puts the hot state of size $2\tau$
below the cold state of size zero. This contradiction proves the
lemma.
\end{proof}

\subsection{Matrix equations}

We now deduce bounded-degree residual equations from Lemma~\ref{lem:stable-kernel} in three steps: first we use a single good geometric Frobenius to split degree-$\le D$ matrix polynomials by weight, next we realize each weight piece in a single cohomological degree~$w$ via Poincar\'e duality and Tate twists, and finally we apply Lemma~\ref{lem:stable-kernel} to evaluation at the identity matrix.

\begin{proposition}\label{prop:residual-equations}
Let $V$ be a direct sum of cohomology groups of smooth projective
varieties over a number field. Suppose the rational comparison
holds after a common finite extension, and use this field for the
Galois images $\Gamma_\ell\subset M(\mathbf Z_\ell)$, with
$M$ the joint Mumford--Tate group. Assume the preceding lemma is
available in every fixed degree for finite sums of cohomologies
of smooth projective varieties over number fields.
Fix $D\ge0$. For all sufficiently large $\ell$, the polynomials
of total degree at most $D$ in the matrix and inverse matrix entries
vanishing on the reduction $H_\ell$ of $\Gamma_\ell$ are exactly
the reductions of the integral equations of $M$ of degree at most $D$.
\end{proposition}
\begin{proof}
Fix the ground field $K'$ of the rational comparison for $V$ first,
independently of $D$. All the groups $H_\ell$ in the conclusion
are reductions of the image over $K'$. Now fix $D$.
Choose Betti bases respecting the cohomological summands. Off-block
entries vanish on both groups, so every monomial containing one
is itself an integral relation. We may therefore work with pairs
of formal matrices $(X_i,Y_i)$ for each summand $V_i$, retaining
separate variables for a matrix and its inverse.
On the polynomial lattice of degree at most $D$ take the action
\[
  (\rho(g)f)(X,Y)=f(Xg,g^{-1}Y).
\]
The variables of a row of $X_i$ form a copy of $V_i$ and those of
a column of $Y_i$ a copy of $V_i^\vee$. Assign them weights $a_i$
and $-a_i$ respectively for $V_i=H^{a_i}$. Write $P_j$ for the
lattice spanned by monomials of weight $j$. The residual equations
form a stable space for the action of $H_\ell$.

Choose a single place of good reduction with residue cardinality $Q$.
On $P_j$ the characteristic polynomial of geometric Frobenius
is rational and independent of $\ell$ away from this place, and its
roots have absolute value $Q^{j/2}$ at every complex embedding.
Indeed this holds on the cohomology groups by smooth proper base
change and the Weil conjectures, and the eigenvalues on monomials
are the corresponding products, with reciprocals for the duals.
Write $F_j(T)$ for these characteristic polynomials on the nonzero
$P_j$. They are pairwise coprime over $\mathbf Q$ by the distinct
weights. Choose an integer $c_D>0$ divisible by $Q$, their coefficient
denominators and the nonzero numerators of their pairwise resultants.
Over $\mathbf Z[1/c_D]$ the resultants are units. Hence there are
polynomials $e_j(T)$ over this ring congruent to $1$ modulo $F_j$
and $0$ modulo every $F_i$ with $i\ne j$. For $\ell\nmid c_D$
evaluate at the action of a lift of geometric Frobenius on
$\bigoplus_i(P_i\otimes\mathbf Z_\ell)$. Its matrix is integral
in the monomial basis, since both the original matrices and their
inverses preserve the cohomology lattices. By Cayley--Hamilton
$e_j$ acts as the identity on the entire $j$th lattice and as
zero on the others, before reduction. Reduction thus gives exactly
the coordinate projector, also for nonsemisimple Frobenius.
Since the reduced Frobenius belongs to $H_\ell$ on the original
system, each projector preserves the space of residual equations.
It suffices to treat one $P_j$.

We give the realization used for this step. For one fixed $j$ take
the direct sum of the ordered tensor products of the indicated row
and column spaces, for words of length at most $D$ and weight $j$.
Multiplication surjects onto $P_j$, with evaluation at the identity
given by a fixed rational functional. Include the empty word for
constants. By Poincar\'e duality replace a dual factor by
$H^{2d_i-a_i}(X_i^{\rm geom})(d_i)$, where $X_i^{\rm geom}$ denotes
the corresponding geometric variety of dimension $d_i$.
Use components separately if necessary. Twist the whole sum and
target by $(-m)$ for a single sufficiently large integer $m$.
Each remaining twist is then a nonpositive integer, realized by
copies of $H^2(\mathbf P^1)$. All the resulting tensor products
are K\"unneth summands in the single degree $w=j+2m\ge0$.
Projecting to these summands and multiplying gives a surjection
from a finite sum $Y$ of full degree-$w$ cohomologies onto
$P_j(-m)$ over $\mathbf Q$. These maps are compatible with Betti
and \'etale comparison by functoriality of the pairings and products.
Choose an integral Betti generator of the Tate line and clear a common
integer denominator in the surjection. This gives a fixed integral
map $\psi:\Lambda\to P_j$ from the Betti lattice of $Y$ modulo
torsion. Its rank over $\mathbf Q$ is $\operatorname{rank} P_j$.
Choose a nonzero maximal minor $m_{D,j}\in\mathbf Z$. For every
$\ell\nmid m_{D,j}$ the corresponding columns give a basis of
$P_j\otimes\mathbf Z_\ell$ and reduce to a basis of $P_j/\ell P_j$.
These choices may depend on $D,j$, but do not vary with $\ell$.

Work over a finite extension $K_{D,j}/K'$ over which this
presentation is defined. For $\sigma$ in its absolute Galois
group write $g_\ell(\sigma)$ for the matrix on $V$.
Equivariance gives
\[
 \psi\rho_{Y,\ell}(\sigma)
   =\chi_\ell(\sigma)^{-m}\rho(g_\ell(\sigma))\psi ,
\]
where $\rho_{Y,\ell}$ denotes the action on $Y$ and
$\chi_\ell$ is the cyclotomic character. Both sides map between
the indicated integral lattices, so this also holds after reduction.
Set $\lambda(v)=\psi(v)(1,1)$. For $\ell=2$ we have
\[
 (\lambda\rho_{Y,2}(\sigma))(v)
   =\chi_2(\sigma)^{-m}\psi(v)(g_2(\sigma),g_2(\sigma)^{-1}).
\]
After every further finite extension the matrices $g_2(\sigma)$
are still Zariski dense in $M_{\mathbf Q_2}$, since $M$ is connected.
The scalar is nonzero. Hence the common kernel over $\mathbf Q_2$
of these rows is the scalar extension of the rational kernel of
\[
 \Lambda_{\mathbf Q}\longrightarrow\mathbf Q[M],\qquad
 v\longmapsto \big(g\longmapsto\psi(v)(g,g^{-1})\big).
\]
Taking annihilators verifies the row-space hypothesis of
Lemma~\ref{lem:stable-kernel} with this rational kernel as $U_*$.
In particular the saturated dyadic lattice is the annihilator of
$(U_*\cap\Lambda)\otimes\mathbf Z_2$ in the integral dual, by
extending a basis of $U_*\cap\Lambda$ to a basis of $\Lambda$.
Only the closure for the original $V$ was used.

Write $I_{\ell,j}$ for the equations in $P_j/\ell P_j$ of
the original $H_\ell$ over $K'$, and put
$\Delta_\ell=(\psi\bmod\ell)^{-1}(I_{\ell,j})$.
It is killed by $\lambda\bmod\ell$ since $1\in H_\ell$.
For $v\in\Delta_\ell$, $x\in H_\ell$ and $\sigma$ over
$K_{D,j}$, put $g=g_\ell(\sigma)\bmod\ell\in H_\ell$.
Reduction of equivariance gives
\[
  (\bar\psi\,\bar\rho_{Y,\ell}(\sigma)v)(x,x^{-1})
  =\bar\chi_\ell(\sigma)^{-m}(\bar\psi v)(xg,(xg)^{-1})=0 ,
\]
where bars denote reduction. Thus $\Delta_\ell$ is stable over
$K_{D,j}$ and over the fixed comparison extension $E_{D,j}$ of
Theorem~\ref{thm:mixed-transport}. Restriction only reduces the
list of $\sigma$ to be tested. The equations continue to test
every $x$ in the original $H_\ell$, so no descent from a smaller
image or unramifiedness of an auxiliary extension is needed.

For fixed $D,j$, apply Lemma~\ref{lem:stable-kernel} over
$K_{D,j}$ with that fixed comparison field. It gives a threshold
$L_{D,j}$ beyond which $\Delta_\ell$ lies in the reduction of
$\Lambda_{U_*}$. For $\ell>\max_j L_{D,j}$ with
$\ell\nmid c_D\prod_j m_{D,j}$, take any $f\in I_{\ell,j}$.
Lift it through $\bar\psi$ to $v\in\Delta_\ell$, then lift $v$
to $v_0\in\Lambda_{U_*}$. Now $\psi(v_0)$ is an integral equation
of $M$ reducing to $f$.
The reverse inclusion follows by evaluating on
$\Gamma_\ell\subset M(\mathbf Z_\ell)$. For fixed $D$ the weights
form a finite list, so the union of the exceptional prime sets
is finite. Neither $K_{D,j}$ nor $E_{D,j}$ is required to be
uniform in $D$. The field in the conclusion remains $K'$.
\end{proof}

\section{Integral images from bounded-degree equations}\label{sec:index}

Write $M\subset\mathrm{GL}(V)$ for the Mumford--Tate group of the direct
sum of our rational cohomology groups. It is connected reductive by
polarizability, with derived group $S$ and torus quotient $T=M/S$.
Use the lattice in Betti cohomology modulo torsion. Integral points mean
the stabilizer of this lattice locally, or equivalently the integral
points of the schematic closure. Spread the group, its derived group
and its quotient over a localization of $\mathbf Z$ so that they are
reductive, semisimple and a torus respectively, the sequence is exact
and the quotient map is smooth. Indeed take schematic closures in
faithful integral matrix coordinates. The group operations, the
map to $T$ and the identification of $S$ with its kernel spread out
by finite presentation. Smoothness holds after further localization
since the nonsmooth loci have constructible images missing the
generic point. Surjectivity is obtained the same way from the
complement of the image. The geometric fibers have the indicated
group types after shrinking, by openness of the reductive locus
and local constancy of the root datum there. In particular,
for the remaining primes a commutator in $M(\mathbf Z_\ell)$
belongs to $S(\mathbf Z_\ell)$ by the kernel identity.
We discard finitely many primes in
such spreading arguments and return to them at the end.

For a common finite extension as in the rational comparison write
$\Gamma_\ell\subset M(\mathbf Z_\ell)$ for the compact Galois image and
$H_\ell$ for its reduction. We use the residual comparison in the
following form. For each fixed $d$, for all sufficiently large $\ell$,
any polynomial of degree at most $d$ in the matrix and inverse matrix
entries vanishing on $H_\ell$ vanishes identically on $M_{\mathbf F_\ell}$.
The same holds with coefficients in $\overline{\mathbf F}_\ell$ by
linear algebra. It holds on a fixed number of copies by applying it to
each variable in succession, with the others first in $H_\ell$, then
successively allowed to lie in the algebraic group. We will use only
bounded degrees. The coefficients of the equations may depend on $\ell$.

\subsection{The torus quotient}\label{sec:torus}
The image of $\Gamma_\ell$ in $T(\mathbf Q_\ell)$ has index bounded
independently of $\ell$ in the image of $M(\mathbf Z_\ell)$. Here the
arithmetic origin of the representations matters. For instance,
bounded-degree equations alone cannot distinguish cyclic subgroups of
$\mathbf G_m$ of increasing order from the full torus.

Choose a faithful rational representation $W$ of $T$. The corresponding
Hodge structure belongs to the tensor category generated by $V$, since
$V$ is faithful on $M$. Decompose the polarizable pure pieces of
$W$ into simple summands. Each has CM type. Apart from Tate
structures these are one-dimensional over a CM endomorphism field
by \cite[Lemma~1 and the preceding paragraph]{Abdulali}. After appropriate Tate twists they
are effective, so by \cite[Theorem~3]{Abdulali} they occur in the
cohomology of CM abelian varieties. Use a product $A$ of
these varieties, adjoining a CM elliptic curve to provide the Tate
object. CM abelian varieties admit models over number fields, so after
a finite extension we can work over the same ground field. Equivalently
$W$ comes by a faithful representation of $T$ pulled back along a
surjection $M_A\to T$, where $M_A$ is the Mumford--Tate torus of
$H^1(A)$. Indeed the Mumford--Tate group of $W$ is $T$, by the defining
minimality of $M$. The two maps to $T$ agree on the joint Mumford--Tate
group of $V$ and $H^1(A)$ since the chosen identification is a
morphism of Hodge structures. Apply the rational comparison to this
joint system after a further common finite extension. This gives the
same identity on the Galois images at every prime. In this step it is
enough that the smaller Galois image give a lower bound on the original
image. The residual comparison will still be used for the original
group.

The image for $A$ has bounded local index by
\cite[Theorem~A(i)]{CadoretMoonen}, using the classical Mumford--Tate
theorem for CM abelian varieties. The index on homology in that
theorem is unchanged on passing to its dual. A fixed surjection of rational tori
$M_A\to T$ sends integral points into a subgroup of uniformly bounded
index in $T(\mathbf Z_\ell)$ at all good primes. To see this, split the
map on rational cocharacter spaces equivariantly for a finite splitting
field, then clear denominators. This factors multiplication by a fixed
integer $b>0$ on $T$ through $M_A$. Away from the primes dividing $b$
and the finitely many primes of bad models, multiplication by $b$ is
surjective on the first congruence kernel by smooth lifting, and its
cokernel on $T(\mathbf F_\ell)$ has size at most $b^{\dim T}$ by counting
its kernel. At each remaining prime a surjection of tori is open on
local points near the identity by the submersion theorem. Its image on
any open compact subgroup therefore contains an open subgroup. Since
the group being bounded is compact, these finitely many indices are
finite as well.

\subsection{The semisimple directions in the reduction}
Set $n=\dim V$ and $d=\dim S$. Use $k=\mathbf F_\ell$ in this
subsection. Put
\[
 U=\operatorname{span}_k\{\log u:\ u\in H_\ell,\ u^\ell=1\}
 \subseteq \mathfrak{gl}(V_k).
\]
The logarithm and exponential on unipotent and nilpotent matrices are
the truncated polynomials of degree at most $n-1$, for $\ell>2n$.
For $X=\log u$ all points of $\exp(tX)$ at $t\in k$ lie in $H_\ell$.
Substituting in fixed equations of $M$ gives polynomials in $t$ of
bounded degree, since the inverse is $\exp(-tX)$. Thus the whole
one-parameter group lies in $M_k$ for large $\ell$. Its image in $T_k$
is trivial, so $U\subseteq\mathfrak s_k=\operatorname{Lie}(S_k)$.

The adjoint action of $H_\ell$ preserves $U$. In bases adapted to $U$
this condition is expressed by a zero matrix block of the adjoint
representation. Its degree in the two matrix variables (matrix and
inverse) is bounded independently of the bases. The residual comparison
implies that $M_k$ preserves $U$, and differentiation makes $U$ an ideal.
The action of each $u$ above on $\mathfrak s_k/U$ is trivial. Indeed
$\operatorname{ad}(\log u)$ acts as zero on that quotient and the
conjugation action is its truncated exponential, by expansion in
degrees at most $2n-2$.

Consequently the image of $H_\ell$ on $\mathfrak s_k/U$ has order
prime to $\ell$. The Sylow $\ell$-subgroups of $H_\ell$ have exponent
dividing $\ell$, by the dimension bound. Jordan's theorem gives an
abelian normal subgroup of index bounded in terms of $d$ alone in the
quotient image. To use the characteristic-zero version, lift the
representation of that prime-to-$\ell$ group to Witt vectors. At each
stage the failure of arbitrary matrix lifts to multiply gives a
$2$-cocycle in the additive matrix module with conjugation action.
Averaging kills this cohomology as the order is invertible. Correct the
lifts by a $1$-cochain and pass to the inverse limit. Faithfulness holds
by reduction, and the finitely many entries lie in a characteristic-zero
field embeddable in $\mathbf C$.

For a fixed factorial $J$ divisible by every such index, the actions of
$x^J$ and $y^J$ commute on the quotient for all $x,y\in H_\ell$.
Again this is a bounded-degree condition, this time on two variables.
Thus it holds for $x,y\in M(\bar k)$. The power map on this connected
reductive group is dominant, since its image contains each maximal
torus over $\bar k$. Hence $S_{\bar k}$ acts trivially on the quotient.
Differentiating gives $[\mathfrak s_k,\mathfrak s_k]\subseteq U$.
The left side is all of $\mathfrak s_k$ at large primes, by spreading
the characteristic-zero equality. We have proved
\[
                         U=\mathfrak s_k .                 \tag{*}
\]

Take $d$ logarithms $X_i$ forming a basis in (*). To count elements
which lift inside the derived group, use commutators. The span of
$(\operatorname{Ad}(h)-1)X_i$ for $h\in H_\ell$ and all $i$ is
$\mathfrak s_k$. A linear form killing this span would be fixed by
$H_\ell$, hence by $M_k$ by residual comparison. It vanishes on
$[\mathfrak s_k,\mathfrak s_k]$, proving the assertion. Choose $d$
such pairs $(h_j,i_j)$ giving a basis and form
\[
 (t_1,\ldots,t_d)\longmapsto
 \prod_{j=1}^d h_j\exp(t_jX_{i_j})h_j^{-1}\exp(-t_jX_{i_j}).
\]
At zero the differential has rank $d$. Some $d$ matrix coordinates give
a polynomial map to affine $d$-space whose Jacobian determinant is
nonzero there. Suppose $d>0$. The two truncated exponentials in a
factor each have degree at most $n-1$. Hence the total degree of
each output coordinate is at most $D_0=2d(n-1)$ and the Jacobian
determinant has degree at most $d(D_0-1)$. These bounds depend only
on the original dimensions, even though the matrices and the
chosen coordinates may vary. The nonvanishing locus has at least
$\ell^d-d(D_0-1)\ell^{d-1}$ rational points by the polynomial
zero bound. In any fiber, points of this locus are isolated and
simple by the Jacobian criterion. The affine B\'ezout inequality
bounds the number of isolated points of $d$ equations in $d$
variables of degrees at most $D_0$ by $D_0^d$, including when
the same fiber has other components. The chosen coordinates thus
take at least $\ell^d/(2D_0^d)$ different values for
$\ell>2d(D_0-1)$. This also bounds from below the number of
distinct matrices in the reduction of
$\Gamma_\ell\cap S(\mathbf Z_\ell)$. Indeed write $X_i=\log u_i$.
For $t\in k$ with integer representative $a$, the polynomial
identity $\exp(tX_i)=u_i^a$ follows from the exponential law in
$k[X_i]$ with $X_i^n=0$. Choose \emph{any} lifts
$H_j,G_i\in\Gamma_\ell$ of $h_j,u_i$ respectively. Each factor
at $t_j$ lifts to $[H_j,G_{i_j}^{a_j}]$ with the convention
$[x,y]=xyx^{-1}y^{-1}$. The two lifts themselves need only be in
$\Gamma_\ell$, since the commutator maps to the identity in $T$.
As $\#S(k)=O(\ell^d)$ by Noether normalization spread from
characteristic zero, the residual index is bounded. For $d=0$ the
semisimple assertion is immediate.

\subsection{The congruence kernel}
For $r\ge1$ write $K_r$ for the kernel of reduction on
$S(\mathbf Z_\ell)$ modulo $\ell^r$. The map
\[
 K_r/K_{r+1}\longrightarrow\mathfrak s_k,\qquad
 1+\ell^r Z\longmapsto Z\bmod\ell
\]
is an isomorphism of additive groups. The defining equations
reduce to their differentials since $2r\ge r+1$. Conversely a
tangent vector therefore gives a point modulo $\ell^{r+1}$
congruent to the identity modulo $\ell^r$. Smoothness lifts it
through each further square-zero extension, and the resulting
compatible system gives an integral point by completeness.

For an arbitrary lift $g\in\Gamma_\ell$ of $u$ as above, write
$A=g-1$. Only its reduction is required to be nilpotent. Thus
$A^n\equiv0\bmod\ell$. The binomial formula, with $\ell>2n$,
gives
\[
        g^\ell\equiv 1+\ell\log u \pmod{\ell^2}.
\]
Indeed $A^\ell$ vanishes modulo $\ell^2$ and
$\binom{\ell}{i}/\ell\equiv(-1)^{i-1}/i\bmod\ell$ for $1\le i<\ell$.
In particular $[H_j,G_{i_j}^\ell]$ belongs to
$\Gamma_\ell\cap K_1$ and has first coordinate
$(\operatorname{Ad}(h_j)-1)X_{i_j}$. These coordinates form the
basis chosen above. Their additive span gives the whole first
graded piece because $k$ is the prime field.

For $r\ge1$ and odd $\ell$,
\[
 (1+\ell^r Z)^\ell\equiv1+\ell^{r+1}Z\pmod{\ell^{r+2}}.
\]
Indeed the middle terms have valuation at least $2r+1$ and the
last has valuation at least $r\ell$. Hence $\Gamma_\ell\cap K_r$
surjects onto $K_r/K_{r+1}$ for every $r$, by powering those same
commutators. Given $x\in K_1$, choose $x_1\in\Gamma_\ell\cap K_1$
with $x_1^{-1}x\in K_2$ and inductively
$x_r\in\Gamma_\ell\cap K_r$ with
$(x_1\cdots x_r)^{-1}x\in K_{r+1}$. The products converge to $x$
and $\Gamma_\ell$ is closed. Thus $K_1\subseteq\Gamma_\ell$.
Combining this with the count and the torus estimate proves a uniform
bound on the local indices at all sufficiently large primes.

Finally at any fixed exceptional prime the Lie algebra of the compact
image is stable under $M_{\mathbf Q_\ell}$ by Zariski density. Its
adjoint quotient in $\operatorname{Lie}(M_{\mathbf Q_\ell})$ has trivial
infinitesimal action by the image, hence finite action by compactness
and the local Lie group theorem. A connected algebraic group has no
nontrivial finite algebraic image, so its derived Lie algebra is
contained in the Lie algebra of the image. The torus estimate supplies
the remaining directions. The closed subgroup theorem now gives
openness. This completes the local index argument.

\section{Specialization, residual semisimplicity, and Brauer groups}\label{sec:applications}

\subsection{One specialization}
For the number-field case of Theorem~\ref{thm:main} apply
Proposition~\ref{prop:residual-equations} and Section~\ref{sec:index}
after the common extension in Section~\ref{sec:rat}. Any further
fixed finite extension is allowed by the same argument. In particular,
the field over which the analytic tests for a particular degree are
made need not work for all degrees at once. A residual equation for
the original image remains an equation over such a field. The
connected rational closure at $2$ remains unchanged.

For general $K$ first make the common extension and choose a smooth
geometrically connected model over its field of constants, shrinking
to have smooth projective families. This model is normal, so the
absolute Galois group of its function field surjects onto its
arithmetic fundamental group. Choose the single closed point of
Section~\ref{sec:rat}, with residue field $k$. Use a topological path
to transport the integral Betti lattices, and its associated \'etale
path for the arithmetic systems. Smooth proper base change and
comparison with finite coefficients identify the image of
$\operatorname{Gal}(\bar k/k)$ with a subgroup of the generic image
in these lattices, simultaneously for the different primes.
The same holds after passing to a finite extension of $k$.
The closed point has the same Mumford--Tate group in the common
marking. Thus its local index bounds bound the generic indices.
Any bounded-degree residual equation on the generic image holds
on this smaller image and therefore comes from the group, as desired.

For residual semisimplicity, the linear span of the matrices of the
reduced Galois image agrees for large $\ell$ with the reduction of
the rational span of $M$ in $\operatorname{End}(V)$. Indeed their
annihilators are the linear equations just compared. To isolate
homogeneous matrix-only forms among all degree-one relations,
take the kernel on the relation lattice of projection to the
constant and inverse-entry coefficients. This kernel commutes
with reduction away from the finitely many primes in the nonzero
Smith factors. Now use the saturated lattice in the
rational span, whose annihilator reduces to the annihilator of the
reduction. The rational span here means the smallest rational
linear space containing the algebraic group, or the scalar descent
of the span of its geometric points. It is an associative algebra.
It is semisimple because $M$ is reductive in characteristic zero
and this module is faithful and completely reducible for that
algebra. The regular trace form on a semisimple algebra in
characteristic zero is nondegenerate. Outside its finitely many
discriminant primes this form remains nondegenerate, whereas a
nilpotent two-sided ideal is in its radical. The reduced algebra is
therefore semisimple. This proves Theorem~\ref{thm:main}.

\subsection{Brauer groups}
We include the geometric step to make clear the use of the
varying-prime assertion. We may extend the ground field once,
since the original invariants inject into the new ones.
For smooth projective $X$ use
\[
 V=H^2(X(\mathbf C),\mathbf Q)(1),\qquad
 D=\operatorname{NS}(X_{\bar K})\otimes\mathbf Q,\qquad W=V/D.
\]
The divisor classes identify $D$ with the Hodge classes by
Lefschetz $(1,1)$ and invariance of the geometric N\'eron--Severi
group under algebraically closed base extension. Thus $W$ has no
Mumford--Tate invariants, by complete reducibility. These are
representations of the joint group used in Theorem~\ref{thm:main}:
include $H^2(\mathbf P^1)$ for the twist and work with its dual.
Over a fixed finite extension the divisor classes are defined.

Let $L$ be the quotient of integral Betti cohomology modulo torsion
(with that twist) by the integral divisor classes modulo torsion.
This is free by $(1,1)$. Outside the primes dividing torsion in
degrees two and three, comparison and the Kummer sequence give
\[
          \operatorname{Br}(X_{\bar K})[\ell]\simeq L/\ell L.
\]
Here $\operatorname{Pic}^0(\bar K)$ is divisible. The action on $W$
is given by matrices of bounded degree in the original entries and
inverse entries, in rational bases with fixed denominators. The
invariant-vector equations are linear in the vector and of bounded
degree in the matrix coordinates. More explicitly the rows of
$g|_W-1$ define a map from $W$ to a finite direct sum of spaces
of bounded-degree functions on $M$. It is injective. Its matrix
can be written over a localization of $\mathbf Z$ by taking the
quotient of the polynomial lattice by the saturated lattice of
relations. A nonzero maximal minor stays nonzero for large $\ell$.
The residual equation assertion of Theorem~\ref{thm:main} now
gives $(L/\ell L)^{\Gamma_\ell}=0$. Thus at every such prime the
entire invariant primary group is zero.

For each remaining prime $\ell$, including those dividing the
cohomological torsion, put $B=\operatorname{Br}(X_{\bar K})$.
All $\ell$ are invertible over $\bar K$. For $a\ge1$ the Kummer
sequence gives finite groups in an exact sequence
\[
 0\longrightarrow \operatorname{NS}(X_{\bar K})/\ell^a
 \longrightarrow H^2_{\mathrm{\acute et}}(X_{\bar K},\mu_{\ell^a})
 \longrightarrow B[\ell^a]\longrightarrow 0 .
\]
Indeed divisibility removes $\operatorname{Pic}^0$, and the
middle group is finite by comparison. The transition maps on
the left are reduction and on the right multiplication by $\ell$.
Surjectivity on the left gives exact inverse limits. After tensoring
with $\mathbf Q_\ell$, the first two terms become
$D\otimes\mathbf Q_\ell$ and $V\otimes\mathbf Q_\ell$,
so the rational Tate module of $B$ is $W\otimes\mathbf Q_\ell$.
It has no invariants by the rational comparison.

If the invariant primary group were infinite, finiteness at each
level would give invariant $b_a$ of exact order $\ell^a$ for
arbitrarily large $a$. For each fixed $j$, the values
$\ell^{a-j}b_a$ with $a\ge j$ lie in a finite set and have order
$\ell^j$. Successive subsequences therefore give compatible
invariants of exact order $\ell^j$ for every $j$. This element of
the inverse limit is killed by no power of $\ell$, contradicting
the rational assertion. This argument uses no good reduction
hypothesis on the field or variety at the chosen prime.
There are only finitely many remaining primes, proving geometric
finiteness.

\paragraph{Proper arithmetic models.}
We detail the reduction to the projective generic fiber in
\cite[Theorem 5.2]{Qin}. Only the exact sequence up to finite
groups in \cite[Theorem 1.2]{Qin} and the cofinite type assertion
in \cite[Proposition 2.2]{Qin} are needed. Start with the given
regular integral $\mathcal X$ proper and flat over $\mathbf Z$.
Apply de Jong \cite[Theorem 8.2]{deJong} over
$\operatorname{Spec}\mathbf Z$, with empty closed subset. This
gives a regular integral alteration $\mathcal Y\to\mathcal X$
and an open immersion of $\mathcal Y$ into a regular projective
compactification over a finite extension of the base. The source
is proper over $\mathbf Z$ because the alteration is proper.
Thus the open immersion also has closed image, and $\mathcal Y$
is projective over $\mathbf Z$.

Let $F$ be the algebraic closure of $\mathbf Q$ in the function
field of $\mathcal Y$. The Stein base is
$\operatorname{Spec}\mathcal O_F$: global functions are integral
over $\mathbf Z$ by properness, and every element of $\mathcal O_F$
is regular on $\mathcal Y$ by normality. The induced morphism
is projective, since its graph is closed in the base change of
the projective $\mathbf Z$-scheme $\mathcal Y$ to $\mathcal O_F$.
At every closed point $\mathfrak p$ of the base and every point
$y$ above it, the map
$\mathcal O_{F,\mathfrak p}\to\mathcal O_{\mathcal Y,y}$ is the
inclusion of subrings of the function field. The target is
torsion-free and therefore flat over this discrete valuation ring,
also at ramified primes. Over the generic point flatness is automatic.
The total space remains the same regular scheme. Its projective
generic fiber $Y$ is regular by localization, hence smooth over $F$.
Its function field is separably generated over $F$ with $F$
algebraically closed in it, so $Y$ is geometrically integral.
Thus all hypotheses of \cite[Theorem 1.2]{Qin} hold. Smoothness of
the special fibers is not required.

In the sequence of that theorem, exact up to finite groups,
\[
 0\longrightarrow \mathrm{Sha}(\operatorname{Pic}^0_{Y/F})
 \longrightarrow \operatorname{Br}(\mathcal Y)
 \longrightarrow \operatorname{Br}(Y_{\bar F})^{\operatorname{Gal}(\bar F/F)}
 \longrightarrow 0 ,
\]
both outer groups are finite.
For $\operatorname{Br}(Y_{\bar F})^{\operatorname{Gal}(\bar F/F)}$
this follows from the preceding geometric argument. For the
Tate--Shafarevich group of $\operatorname{Pic}^0_{Y/F}$ it follows
from \cite[Theorem 1.1]{Sha}, applied to this abelian variety over
the number field $F$. Thus the kernel of the map on the right
has a finite subquotient with finite discarded groups, and the image
is finite as well. Hence $\operatorname{Br}(\mathcal Y)$ is finite.

The kernel of pullback from $\operatorname{Br}(\mathcal X)$ to
$\operatorname{Br}(\mathcal Y)$ is killed by the degree of the
function field extension, by restriction and corestriction on
fields and injectivity into the generic Brauer group for a
regular integral scheme. Write the degree as $\prod_p p^{a_p}$.
By \cite[Proposition 2.2]{Qin} applied to the original regular
integral flat scheme of finite type over $\mathbf Z$, each
$\operatorname{Br}(\mathcal X)[p]$ is finite. Induction by
multiplication by $p$ gives finiteness at exponent $p^{a_p}$.
The kernel is therefore finite. This proves
Theorem~\ref{thm:brauer} without using arithmetic Brauer finiteness
in the comparison argument.

\section{Discussion}\label{sec:discussion}

In Theorems~\ref{thm:main} and~\ref{thm:brauer} we establish the local-index integral Mumford--Tate conjecture, exact degree-$D$ residual equations, mod-$\ell$ semisimplicity for $\ell \gg 0$, and finiteness of $\operatorname{Br}(\mathcal{X})$ for every regular integral scheme proper and flat over $\mathbf{Z}$. Comparing a growing odd prime~$\ell$ against a shallow $2$-adic displacement on a single mixed-level wire lets us treat arbitrary smooth projective cohomology $H^j(X)$ without the Shimura-variety moduli of~\cite{CadoretMoonen}. In a companion paper~\cite{GoelMixed}, we extend this pure projective comparison to all rational mixed Nori motives, obtaining uniform local indices and an open simultaneous adelic image on the unipotent radical.

Notice that Section~\ref{sec:index} already implies Serre's commutator-containment clause at large primes: since $K_1 \subseteq \Gamma_\ell$ and $[S(\mathbf{F}_\ell):\overline{\Gamma_\ell\cap S(\mathbf{Z}_\ell)}]$ is bounded uniformly in~$\ell$, Tits's simplicity theorem for finite groups of Lie type forces $\Gamma_\ell$ to contain the image $\pi(\tilde S(\mathbf{Z}_\ell))$ of the simply connected cover $\pi : \tilde S \to S$---and hence $[M(\mathbf{Z}_\ell), M(\mathbf{Z}_\ell)]$---for all sufficiently large~$\ell$. By contrast, four genuinely open boundaries remain: full adelic openness in the infinite product $\prod_\ell M(\mathbf{Z}_\ell)$ (especially the non-simply-connected abelianization $S(\mathbf{A}_f)/\pi(\tilde S(\mathbf{A}_f))$ and torus gluing), uniformity across algebraic families, effectiveness of the bounds, and torsion Brauer groups of normal singular models.

\begin{conjecture}[Serre's adelic openness under Hodge-maximality~\cite{Serre77,CadoretMoonen}]\label{conj:adelic}
Let $V$ and $M = \mathrm{MT}(V)$ be as in Theorem~\ref{thm:main}, and suppose that $V$ is Hodge-maximal in the sense of~\cite[Definition~2.3]{CadoretMoonen}. Then after a finite extension $K'/K$, the adelic Galois image $\Gamma \subset M(\widehat{\mathbf{Z}})$ is open in $M(\mathbf{A}_f)$.
\end{conjecture}

Conjecture~\ref{conj:adelic} extends Serre's adelic conjecture~\cite{Serre77} and the abelian-variety and K3 theorems of~\cite[Theorems~A(ii) and~B]{CadoretMoonen} to arbitrary smooth projective cohomology $V$. Combined with~\cite{GoelMixed}, a proof of Conjecture~\ref{conj:adelic} for pure $V$ would also characterize full adelic openness in $G(\mathbf{A}_f)$ for every rational mixed Nori motive.

\begin{conjecture}[Uniform local index bounds in smooth projective families]\label{conj:families}
Let $\mathcal{X} \to S$ be a smooth projective morphism over a number field~$K$, and fix a cohomological degree~$j$. Across all $K$-rational fibers $s \in S(K)$ whose Mumford--Tate group equals the generic Mumford--Tate group $M$ of the family, there is a constant $C(\mathcal{X}/S,K)$ such that, after replacing $K$ by a finite extension depending only on the family (and bounded-degree extensions of fibers), the uniform local index bound $\sup_\ell [M(\mathbf{Z}_\ell):\Gamma_{\ell,s}] \le C(\mathcal{X}/S,K)$ holds uniformly in~$s$.
\end{conjecture}

Conjecture~\ref{conj:families} extends uniformity expectations for abelian schemes~\cite{CadoretMoonen} to general smooth projective families, where the pure reductive setting avoids the Kummer $p$-divisibility obstructions that break naive uniformity in mixed $1$-motive families~\cite{GoelMixed}.

\begin{openquestion}[Effective bounds on $C(V,K)$, $\ell_0(D)$, and $|\operatorname{Br}(\mathcal{X})|$]\label{oq:effective}
Because the ultrafilter limit in Theorem~\ref{thm:mixed-transport} is non-effective, can one obtain explicit upper bounds on the uniform local index bound $C(V,K)$, the degree-$D$ residual threshold $\ell_0(D)$, and the order $|\operatorname{Br}(\mathcal{X})|$ in terms of the Betti numbers, degrees, and heights of $X$ and $\mathcal{X}$?
\end{openquestion}

\begin{openquestion}[Torsion Brauer groups of normal singular proper flat $\mathbf{Z}$-schemes]\label{oq:singular}
Regularity cannot simply be dropped from Theorem~\ref{thm:brauer} for the full cohomological Brauer group: for a singular proper flat scheme such as $\mathbf{P}^1_{\mathbf{Z}} \times_{\mathbf{Z}} C_0$ (with $C_0$ a nodal rational curve), Grothendieck's normalization sequence embeds $\mathbf{Z}$ into $\operatorname{Br}(\mathcal{X})$. For a normal (possibly singular) integral scheme $\mathcal{X}$ proper and flat over $\operatorname{Spec}\mathbf{Z}$, is the torsion cohomological Brauer group $\operatorname{Br}(\mathcal{X})_{\mathrm{tors}}$ (or the Azumaya Brauer group $\operatorname{Br}_{\mathrm{Az}}(\mathcal{X})$) always finite?
\end{openquestion}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Proofs of the varying-level different and radius estimates}\label{sec:gauss}

\subsection{The different before specialization}
The estimate of Lemma~\ref{lem:gauss} gains a factor of order $p$ in the excess over~$1$ compared with a bound by the valuation of the group order, compensating for inertia of order~$p$ at a puncture.

\begin{proof}[Proof of Lemma~\ref{lem:gauss}]
The value group is divisible. The Gauss field is a one-dimensional
analytic field of type $2$ over the algebraically closed
$\mathbf C_p$, since its residue field has transcendence degree one.
Thus it is stable by \cite[Assumption~6.2.1(i) and Theorem~6.3.1(iii)]{Stable},
as recalled in \cite[Example~4.2.5]{Temkin}. Hence the extension is defectless
and its degree is the residue degree. Lift the maximal separable
residue subextension to an unramified field $E$ between $F$ and
$L$. Put $k=\widetilde E$. The extension $L/E$ is Galois with
purely inseparable residue extension of degree $q=[L:E]$, a power
of $p$. The unramified step has trivial different. Assume $q>1$.

The field $k$ is finite separable over
$\overline{\mathbf F}_p(T)$, so $[k:k^p]=p$. Thus the residue
extension is $k^{1/q}$ and is generated by a root of $Y^q-a$
for $a\in k\setminus k^p$. Lift this root to $y\in\mathcal O_L$.
Residue independence and equality of value groups show that the
powers $1,y,\dots,y^{q-1}$ are an orthonormal basis over $E$.
In particular they are a basis of the valuation ring over
$\mathcal O_E$. Write $P$ for the monic minimal polynomial. It
reduces to $Y^q-a$, and by the monogenic different formula
$D=D(L/F)=v(P'(y))$.

Let $J=\operatorname{Gal}(L/E)$. It is conjugate to a subgroup
of the upper unitriangular group, by taking fixed vectors and
inducting on the dimension. Its exponent is $p$ and its nilpotence
class $s$ satisfies $1\le s\le n-1$. To apply the local field
ramification bound of Abrashkin, we will realize this same group
over finite extensions of $\mathbf Q_p$ while retaining a lower
bound for the different.

\paragraph{A finite list of conditions.}
Write $g(y)=A_g(y)$ in the integral power basis for $g\in J$.
Use $A_1(Y)=Y$. Modulo $P$, the following differences vanish:
\[
 P(A_g(Y)),\qquad A_g(A_h(Y))-A_{hg}(Y).
\]
Here the order is reversed because $h$ acts on the value of the
polynomial for $g$. Each $P'(A_g(Y))$ modulo $P$ has minimum
coefficient valuation $D$. For distinct $g,h$ the minimum for
$A_g-A_h$ is at most $D$, by factoring the derivative at $g(y)$.

Choose a primitive generator of $k/\overline{\mathbf F}_p(T)$
and lift its monic polynomial to $H(T,U)$ with integral Gauss
coefficients in $\overline{\mathbf Q}_p(T)$. A root generates $E$
and again its power basis is orthonormal. Fix $M>3D+5$. Approximate
the coefficients of $P,A_g$ in the latter basis by rational
functions of $T$ over $\overline{\mathbf Q}_p$ to error of valuation
$>M$. Keep all monic constraints and the identity map exact.
This is possible by density. The approximations retain all the
specified minima, and the two displayed remainders now have
coefficient valuations $>M$. Indeed reducing first by $P$ and
then by $H$ involves only integral polynomial operations. In what
follows use these approximations.

All this data is defined over some finite extension $K_0$ of
$\mathbf Q_p$. Include $\mu_p$ and, enlarging $K_0$ if necessary,
constants realizing each of the finitely many coefficient minima.
For each rational function of integral Gauss norm at most one,
normalize the denominator to have Gauss norm one, so the numerator
is integral. On the residue curve $H=0$ avoid the zeros of these
denominators and impose $H_U\ne0$. Each asserted minimum among
the coefficients in the $Y$ basis persists on a nonempty open:
divide by a constant of that valuation and retain a nonvanishing
coefficient in residue. Here the powers of $U$ are independent
at the generic point. The lower bounds on the error terms persist
by the same normalization. Shrink the open so that $da/dT$ is
nonzero, possible since $T$ separates $k$ and $a\notin k^p$.
Choose one residue point there and enlarge $K_0$ by a finite
unramified extension to contain its coordinates in residue.
The residue field is now finite and perfect, so it also contains
the unique $q$th root needed for translation. All approximation
choices, normalizing constants, nonvanishing tests, the residue
point and the inclusion $\mu_p\subset K_0$ are fixed at this
stage. In particular $M$ measures precision in units of $v(p)=1$.
Increasing the absolute ramification index does not decrease any
of those lower bounds. The rational denominators used on the
chosen sheet are units at every lift of the residue point.

\paragraph{Eisenstein specialization.}
Take a further totally ramified extension $K$ of arbitrarily
large absolute ramification index $e_K$, with uniformizer $\pi$.
Lift the chosen first coordinate to $t\in\mathcal O_K$ and the
second by Hensel's lemma on the specified \'etale sheet. Fix a lift
$c$ of the unique residue root of the specialized $P$. Varying
$t$ by $\pi z$ on this sheet changes $P(c)$ modulo $\pi^2$ by
$\pi z$ times a lift of $-da/dT$, by first-order Taylor expansion.
Thus one can make $v(P(c))=1/e_K$. The polynomial $P(Y+c)$
is Eisenstein since its reduction is $Y^q$.

Let $y'$ be a root of the specialized $P$ and $K'=K(y')$.
A polynomial of degree less than $q$ whose coefficient minimum
is $b$ now has value at $y'$ of valuation in $[b,b+1/e_K)$.
Indeed translation by $c$ preserves that minimum, and the powers
of the uniformizer $y'-c$ have distinct valuations modulo
$(1/e_K)\mathbf Z$. In particular the derivative valuations at the
approximate roots $A_g(y')$ are less than $D+1/e_K$ and the
pairwise difference valuations are less than $D+1/e_K$.
Hensel's lemma produces $q$ distinct roots in $K'$ at distances
of valuation greater than $M-D-1/e_K$ from those approximations.
Thus $K'/K$ is Galois. Integral polynomial substitution does not
decrease the valuation of a difference. It follows from the
composition congruences and separation of the roots that these
automorphisms have exactly the multiplication table of $J$.
Moreover
\[
                    D\le v(\mathfrak D_{K'/K})<D+1/e_K
\]
by the derivative formula, since the translated root is a
uniformizer.

For every such $K$ we have $K/\mathbf Q_p$ finite and
$\mu_p\subset K_0\subset K$. Thus $K'$ lies in the maximal
extension denoted $K[s,1]$ in \cite[Theorem~4.5]{Abrashkin}:
the recovered group has exponent $p$ and class $s<p$.
Upper numbering is compatible with quotients, so the last break
of $K'/K$ is at most $e_K(1+s/(p-1))$, dropping a nonpositive
term. The upper-numbering different formula bounds
$v(\mathfrak D_{K'/K})$ by one plus the last break, divided by
$e_K$. Indeed in the upper integral starting at $-1$ the
normalized integrand before division by $e_K$ is
$1-1/|J^u|$. In particular
\[
 D\ \le\ v(\mathfrak D_{K'/K})
 \ \le\ 1+\frac{s}{p-1}+\frac{1}{e_K}.
\]
Here the first inequality uses the lower endpoint for the
specialized derivative of the identity representative. No break
is transported from a field with imperfect residue field. The
left side is fixed, and adjoining roots of a uniformizer of
$K_0$ gives arbitrarily large $e_K$. This proves the claim.
\end{proof}

\subsection{A uniform radius at a puncture}\label{sec:marked-radius}
The issue with extracting an $\ell$th root at the start is that
a loss in the logarithmic radius of the new variable would be
multiplied by $\ell$ in the original variable. We first control
when different components over the center can join.

\begin{lemma}\label{lem:tame-action}
For $p\ne\ell$ let $P$ be a finite $p$-subgroup of
$\mathrm{GL}_n(\mathbf F_\ell)$. The prime-to-$p$ part of the
order of the group of automorphisms of $P$ induced by its linear
normalizer is at most a constant $C_n$.
\end{lemma}
\begin{proof}
Over $\overline{\mathbf F}_\ell$ the representation is a direct sum
of irreducibles, each monomial. Indeed, for an irreducible
representation pass to the faithful quotient. If it is nonabelian,
adjoin to its center a noncentral element central modulo the center.
The resulting abelian normal subgroup does not act by scalars, by
faithfulness. Its weight spaces form a single orbit. A stabilizer
acts irreducibly on its weight space, since a proper nonzero invariant
subspace and its translates would give such a subspace of the whole
representation. Induct on the group order and translate the basis
over that orbit. This proves the assertion, including the immediate
abelian case. The diagonal subgroup in a monomial basis is therefore
an abelian subgroup of $P$ of index at most $n!$.

Here is the short characteristic-subgroup argument. Maximize
$|H|\,|C_P(H)|$ among subgroups of $P$. The intersection of any two
maximizers is a maximizer, since the product of the values on the
intersection and the join is at least the original product by the
subgroup order formula and
$C_P(\langle H,K\rangle)=C_P(H)\cap C_P(K)$.
The centralizer of a maximizer is again a maximizer by double
centralization. Thus the smallest maximizer $A$ is characteristic
and lies in its centralizer. The preceding abelian subgroup gives
$|A|\,|C_P(A)|\ge |P|^2/(n!)^2$, hence $[P:A]\le(n!)^2$.

The normalizer permutes at most $n$ characters of $A$ that together
separate its points, and acts on the set $P/A$. The resulting kernel
in the induced automorphism group fixes $A$ pointwise and acts
trivially on $P/A$. It embeds in $A^P$ by
$\alpha\mapsto(\alpha(x)x^{-1})_{x\in P}$, hence is a $p$-group.
One can take $C_n=n!\,((n!)^2)!$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:marked-radius}]
Normalize over the center and work on any smaller closed disk.
For the Gauss point $x_r$ of radius $r$ put
\[
 u=\log_p r,\qquad D(u)=-\log_p\delta_f(y),\qquad f(y)=x_r,
\]
where $\delta_f$ denotes the different function of
Cohen--Temkin--Trushin \cite{CTT}. The $G$-action makes this
independent of $y$. By \cite[\S3.5.11, Theorems 4.6.4 and
6.1.9]{CTT} we may use simultaneous skeleta containing the radial
path to zero. The function $D$ is continuous, piecewise linear,
and initially equal to $v_p(e)$.

\paragraph{The slope formula.}
Cut at a type-two point interior to a radial edge, away from images
of vertices. In a component of the preimage of the closed disk of
radius $r$ write $m$ for the degree, $g$ for the genus
\cite[\S6.2.1]{CTT}, and $b$ for the number of boundary points.
Every component is surjective by finite flatness. The stabilizer of
a component is transitive on the points above $x_r$ in that component,
of common local degree $d=m/b$. At such a boundary vertex the inward
slope of $\log\delta_f$ in the source metric is $d D'(u)$, by the
annular length formula \cite[Lemma 3.5.8]{CTT}. Thus its differential
index \cite[\S4.5.5]{CTT} is
\[
 2d-2-(d-1-d D'(u))=d-1+d D'(u).
\]
Only the inward skeletal branch contributes to the sum of slope
indices, by \cite[Theorem 6.1.9]{CTT}. Over the center the indices
sum to $(m/e)(e-1)$. The genus formula
\cite[Theorem 6.2.3]{CTT} gives
\[
 2g-2=-2m+m-m/e+m-b+mD'(u).
\]
In particular
\begin{equation}\label{eq:radial-slope}
 D'(u)=\frac1e+\frac{2g+b-2}{m}\ \ge 0,\qquad
 m>e\ \Longrightarrow\ D'(u)\ge\frac{1}{2e},
\end{equation}
since $e\mid m$. The degrees of nested components cannot decrease.

The slopes are nondecreasing as well. Apply the same genus formula
over the closed annulus between two such cuts $u_1<u_2$. For a
component of degree $m'$ and genus $g'$ with $b'$ boundary points,
the sign of the slope term reverses at the inner end, and there is
no ramification at classical points. Thus
\[
 m'\big(D'(u_2)-D'(u_1)\big)=2g'+b'-2\ge0.
\]
Indeed the component surjects onto the annulus and meets both ends.

\paragraph{The place $p=\ell$.}
At type-two points the preceding Gauss bound gives
$D\le 1+(n-1)/(p-1)$, hence the same holds throughout by continuity.
Once $m>e$, integration of \eqref{eq:radial-slope} bounds the
remaining length in $u$ by
\[
 2e\left(1+\frac{n-1}{p-1}-v_p(e)\right)\le 2n
 \qquad (e=1\text{ or }p).
\]
Consequently $m=e$ on all generic cuts with $r<a p^{-2n}$.

\paragraph{The places $p\ne\ell$.}
Here $D$ starts at zero and $D\le v_p(|G|)$ by
\cite[Theorem 4.2.6(i)]{CTT}, since every local degree divides $|G|$.
Suppose there is a first positive slope. At the preceding vertex
$\delta_f=1$. The corresponding extension of completed residue fields
is unramified with separable residue extension. Indeed it is
defectless with unchanged value group as in the Gauss argument.
After the maximal unramified subextension the residue extension
is purely inseparable and simple, and a lifted residue generator
gives an integral power basis. Any nontrivial remaining degree would
give zero derivative in residue, contrary to $\delta_f=1$.
The map on residue curves is therefore separable Galois with
group the decomposition group.

Choose an outward branch $v$ at a vertex over this cut.
Its stabilizer $J$ in that decomposition group is the inertia group
at the corresponding point of the residue curve, as the constant
residue field is algebraically closed. Write $m_v=|J|$.
In the proof of \cite[Theorem 4.5.4]{CTT}, the scalar normalizing
the differential is now a unit. Thus the slope index
$-\operatorname{slope}_v\delta_f+m_v-1$ is the order of the
differential of the separable reduction, its classical different
exponent. The outward slope of $\log\delta_f$ is $-m_v D'_+(u)$.
Hilbert's different formula in lower numbering yields
\begin{equation}\label{eq:first-break}
  m_vD'_+(u)=\sum_{i\ge1}(|J_i|-1).
\end{equation}
Write $P=J_1$ and $t_0=|J/P|$. Positive slope gives $P\ne1$.
Let $j\ge1$ be the first index with $J_j\ne J_{j+1}$, so $J_j=P$.
The tame quotient acts on $J_j/J_{j+1}$ by the $j$th power
of its faithful tangent character, up to inversion. Indeed conjugate
the expansions $z\mapsto z+c z^{j+1}+\cdots$ in a uniformizer $z$.
The image has order $t_0/\gcd(t_0,j)$, at most $C_n$ by
Lemma~\ref{lem:tame-action}. Thus $j\ge t_0/C_n$ and
\[
 D'_+(u)\ge \frac{j(|P|-1)}{t_0 |P|}\ge\frac{1}{2C_n}.
\]
This bound persists at all larger radii by monotonicity.
Integration and \eqref{eq:radial-slope} give $m=e$ at all generic
cuts with $r<a p^{-2C_n v_p(|G|)}$. If $D$ stays zero the conclusion
follows directly from \eqref{eq:radial-slope}.

\paragraph{Extending the marking.}
Write $D_\rho=\{|t|\le\rho\}$ and $D_\rho^*=D_\rho\setminus\{0\}$.
Take a generic cut $\rho\in|\mathbf C_p^\times|$ below the bound
just proved for $m=e$. Put $I=\operatorname{im}(\mu_e\hookrightarrow G)$.
Use the component $z^e=t$ of the induced model indexed by the
identity coset. Via the marking it selects a component of the
normalization above $D_\rho$, since the small punctured Kummer
disk is connected. The stabilizer contains $I$ and has order $m$
by the free transitive action on a geometric fiber away from zero.
It is therefore $I$. Over $D_\rho^*$ this component is an $I$-torsor.
The sheaf of $I$-equivariant isomorphisms from the Kummer component
to it is itself an $I$-torsor $\mathcal P$, by translation on the
source and commutativity of $I$. The marking supplies a section
$s_0$ of $\mathcal P$ near zero.

Choose $0<b<c<\rho$ in the value group with $s_0$ defined on
$D_c^*$. Cover $D_\rho$ by the affinoids $D_c$ and
$\{b\le |t|\le\rho\}$. Glue the trivial $I$-torsor on $D_c$ to
$\mathcal P$ on the annulus by $i\mapsto s_0\cdot i$ on
$\{b\le |t|\le c\}$. Its inverse is the coordinate relative to
$s_0$, so the transition maps satisfy the cocycle condition.
Finite \'etale algebras glue on this admissible cover. On $D_c^*$
the same formula identifies the glued torsor with $\mathcal P$,
compatibly with the identity on the outer annulus.

Identify $I$ with $\mu_e$. The Kummer sequence and the vanishing
of the Picard group of the one-variable Tate algebra give an
equation $y^e=F(t)$ with $F$ a unit on $D_\rho$. Divide out a
constant root of $F(0)$. The unit criterion gives
$F(t)/F(0)=1+w(t)$ with $w(0)=0$ and $\|w\|_\rho<1$.
If $p\nmid e$, the coefficients of $(1+w)^{1/e}$ are $p$-integral.
If $e=p$, set $\eta=p^{-p/(p-1)}$. Then
\[
 \|w\|_{\eta\rho}\le\eta\|w\|_\rho<\eta,\qquad
 \left|\binom{1/p}{j}\right|=p^{j+v_p(j!)}
          \le \eta^{-j}.
\]
Thus the series converges on the closed disk of radius
$\rho'=\eta\rho$ in this case, and on $\rho'=\rho$ otherwise.
Multiply the root by a constant in $\mu_e$ so that the section
at zero is the identity in the chosen trivialization. It is then
the identity on the connected disk $D_{\min(c,\rho')}$ in those
coordinates, so it recovers $s_0$ on its punctured part.
Induction from $I$ to $G$ gives the required marked isomorphism
on $D_{\rho'}^*$.

For two such cuts, the two $G$-isomorphisms agree near zero.
Their equalizer on the smaller punctured disk is open and closed,
as is seen after \'etale trivialization, and this disk is connected.
Hence they agree on the entire overlap, independently of the
auxiliary radii or equations. Taking cuts cofinal below the
bound for $m=e$ gives a compatible exhaustion. At $p=\ell$
the total loss in $\log_p$ radius is at most
$2n+\mathbf 1_{e=p}\,p/(p-1)\le 2n+2$.
The shrinkage is in $t$ itself. At $p\ne\ell$ there is no
additional loss. This proves the proposition.
\end{proof}

\paragraph{Initial disks and absolute weights.}
For the fixed finite list of punctured lines used below, choose affine
coordinates with infinity removed. Include all punctures, chart poles
and ordinary centers in the data field $F$, enlarged once if necessary.
For each chart and center $c$ use $w=x-c$. A center at infinity
is treated in a fixed reciprocal chart. Use the finite set $\mathcal D$
of nonzero differences $b-c$ to finite excluded points $b$ in
these charts. For $v\mid p$ normalize $|p|_v=p^{-1}$ and put
\[
 n_v=\frac{[F_v:\mathbf Q_p]}{[F:\mathbf Q]},\qquad
 a_v=\min\bigl(\{1\}\cup\{|d|_v:d\in\mathcal D\}\bigr).
\]
The open disk $|w|_v<a_v$ avoids every other excluded point.
The frame covers at every level are \'etale off the same punctures
in characteristic zero. Thus these disks work simultaneously for
all levels, even at a place of bad reduction. In particular $a_v=1$
away from a fixed finite set and
\[
 \sum_{v\nmid\infty} n_v\log a_v^{-1}
 \le \sum_{d\in\mathcal D} h(d^{-1}),
\]
where $h$ is the absolute logarithmic height. The same choice with
ordinary absolute values works at infinity by complex covering theory.

If a fixed power substitution $w=t^{m_0}$ is needed to kill the
semisimple part of inertia, start in the $t$-coordinate with radius
$a_v^{1/m_0}$. Use $m_0=1$ at an ordinary center or for a chart
already made unipotent. For $\ell>n$ the resulting unipotent
inertia modulo $\ell$ has order $1$ or $\ell$. A marking exists
near zero by normalization of the algebraic cover in characteristic
zero and the local power series inverse theorem. The proposition
gives radius $a_v^{1/m_0}p^{-L_p}$ in $t$. In particular the
Puiseux expansions in $w$, allowing the root $w^{1/(m_0 e)}$,
converge for $0<|w|_v<R_v=a_v p^{-m_0L_p}$.
There is no additional factor $e$ in this loss, since the
proposition measures the radius before taking the $e$th root.
With $\sum_{v\mid p}n_v=1$ we obtain
\[
 \sum_{v\nmid\infty} n_v\log(a_v/R_v)
 =m_0\sum_p L_p\log p
 \le m_0(2n+2+2C_n n^2)\log\ell .
\]
Indeed the non-$\ell$ sum costs at most $2C_n\log |G|$ before
multiplication by $m_0$, taking $G=\mathrm{GL}_n(\mathbf F_\ell)$
if needed. For a common radius take the minimum over the fixed
charts and bound its loss by their sum. Extending the data field
preserves these estimates because the weights above each old
place add to its original weight.

\section{Simultaneous measurements at two primes}\label{sec:measure}

\subsection{Readings on alphabets of two prime factors}\label{sec:mixed-entropy}
We write A for \emph{Adelic comparison for tensors and Hodge filtrations},
M for \emph{Monodromy and algebraic relations among periods} and
S for \emph{The $p$-adic Schanuel conjecture}, all in the 11 December 2026 GitHub
release (dated December 2026 on their title pages). Section and theorem numbers following those letters refer to those
texts. We use the metric and arithmetic comparison results there as inputs.
We give the modifications for one varying prime in detail.
It is important to allow products of binary and odd alphabets in a
\emph{single} measurement. Comparison separately at the two primes would
lose the test used below.

Wang, \emph{Mumford--Tate comparison and arithmetic monodromy},
Sections 5.1--5.2, treats the simultaneous register calculus for a
fixed odd prime. His Lemma 5.1 compares balanced readings of equal
cardinality on mixed alphabets. In the application here the cells
of a metric partition on a mixed group can have unequal sizes.
We include the argument for arbitrary statistics, using an extra
uniform coordinate to compare balanced codes of different rates.

Fix the macroscopic scale $k$ for now, and fix an odd prime $\ell$,
which may depend on $k$. All cloud limits, stabilizations and choices
of finite representatives in this subsection are taken with both fixed.
In A, Sections B--D, allow dimensions $2^a\ell^b$, with the same
bounds on logarithmic dimension. We recall why the resulting spaces
support the operations we use.

\paragraph{The two alphabets.}
Use the proof in S, Appendix A.1, for the odd factor, with $\ell$ in
place of five. Only the archimedean template theorem is needed.
Include a primitive $\ell$-th root $\zeta$ and the square roots of
$2,\ell$ in the data field. On $D=\mathbf F_{\ell^m}$ the matrix is
$|D|^{-1/2}(\zeta^{\operatorname{Tr}(xy)})_{x,y\in D}$.
Its square negates the label, preserving a shared tensor by simultaneous
negation at the taps. Opposite transforms on $(u,u+f(x))$ give equal
frequencies by summing over $u$, with remaining character
$\zeta^{\operatorname{Tr}(z f(x))}$. Thus changes of basis use the inverse
transpose. For the mask of A, Section B8, with two bases of size $n$,
a cut with $j$ straddling pairs and rank $a$ of the forms wholly opposite
the hub has cut rank $|D|^{j+a}$. Indeed, if the opposite side meets $b$
pairs the two projections of the additive code have orders $|D|^{b+a}$
and $|D|^{3n+j-b}$, and the code has order $|D|^{3n}$. The cut formula
for additive codes gives the same cold calculation as in S.
The four lines exist for $\ell\ge3$, and at positive limiting rate the
fields grow past every fixed Vandermonde length. Zero rate contributes
zero distance. Balanced switches use integral permutation endpoints.
The bridge in A, Proposition A.12, allows arbitrary dimension by powers
and padding. In particular, no prime-dependent loss is introduced into
the balanced switch error.

\paragraph{Finite tests for the templates.}
Write $B'$ for the cloud index. At fixed $k$ the number field, including
the constants above, is fixed throughout the $B'$ limit. Taking all
lifts under the extension has kept the original packet masses.
Enumerate the coordinate and three-line tests of A, Section B10, for
both primes, including rational width rates, temperatures, thresholds,
both orientations and positive rational tolerances. For each test the
limiting tail integral equals the cold one almost surely by the
balanced-switch and wall arguments of A, Sections B9--B10, with the
preceding mask calculation. In particular for every \emph{fixed}
prefix the probability of satisfying its tolerances tends to one
along the cloud ultrafilter. This holds conditionally at every
archimedean place since there are finitely many of positive weight
at fixed $k$. There is no uniform lower bound on these weights
as $k$ varies, and none is needed.

For example, with just these tests, use the largest prefix length
$m\le B'$ for which the failure probability at each of the finitely
many places is at most $1/m$, allowing the empty prefix. Then
$m\to\infty$ along the cloud ultrafilter. When imposing further
conditions of positive limiting probability we make the joint
selection described at the end of Appendix~\ref{sec:mixed-transport}.
The probability-one assertion concerns the limiting countable family.
For arbitrary widths at this fixed $k$, approximate the logarithmic
rate to within $\delta$ by a digit rate rational in the chosen base.
The coordinate and three-line calculations split in an additive basis.
The excess digits cost at most $2\delta+o(1)$ in log dimension per
copy, with rounding cost at most $(\log\ell+\log 2)/B'$.
By the product metric and cold contraction their contribution to
distance is $O(\sqrt{\delta})$ at fixed temperature bounds. First pass
to the cloud limit, then let $\delta$ decrease to zero. This proves
the template formulas there for each $k$ without a rate in $\ell$.

A shared tensor with common taps on a product is the tensor product of the
two shared tensors. Theorem B.12 of A therefore gives the anchor line with
squared speed the sum of the two log cardinalities in the units of A,
Section D2. Use the separate apartments of Theorem B.13 when necessary.
At a common tap, whenever the controller interval contains the target
interval (in particular at equal temperatures, as in \cite[p.~18]{Wang}),
permutations on the entire target controlled by the entire controlling
label are implemented there, even if they mix primes.
For the amplifications in Section D1 include infinitely many auxiliaries
of each prime-power type. Moving a finite approximation into a subsupply
with infinitely many of each type gives the same isometric embeddings and
permutation invariance. The replica count still doubles. The dyadic
construction embeds by the centered product rule. Its metric, W disks and
energies on closed surfaces are preserved by these embeddings, as in A,
Sections C6--C9. For the control rules of A, Section D4, the spare register
may have either or both prime factors. Enlarge the target with the spare
copy of the control and enough bits for size at least eight, and duplicate
each permutation on a further bit to make it even. The alternating-group
argument of S, Appendix A.2, then applies at fixed $k$.

\paragraph{Different prime factors in a refinement.}
A balanced partition is a statistic with fibers of equal size. Two
balanced partitions can have almost the same rate without the smaller
cardinality dividing the larger. Here is a replacement for the
divisibility step in A, Lemma D.2. Entropies and squared distances in
the following argument are per copy, with any replica normalization
understood. Use units in which a balanced reading of amplitude one
has squared speed its entropy, and a common bottom with starting
top at zero.

\begin{lemma}\label{lem:mixed-refine}
Let $P,Q$ be balanced partitions in the cloud limit with limiting
rates $L_P,L_Q$. Suppose $Q$ is determined by $P$ outside a fraction
tending to zero on the whole cloud word. For their readings at amplitude $t\ge0$,
\[
 d(r_P(t),r_Q(t))^2\le t^2(L_P-L_Q).
\]
\end{lemma}
\begin{proof}
Adjoin an independent uniform coordinate $U$ of the cardinality of $Q$,
with the cyclic law. At $x=r_P(t)\otimes r_U(t)$ the translation
$U\mapsto U+Q$ fixes the state. Indeed, translation by the predictor
from $P$ fixes it by template control. The rank of the difference
between the permutations divided by the dimension is at most the
fraction of exceptional words, so the two give the same point
by A, Section B3. The predictor here is chosen on a whole word
at fixed finite bottom. An error on a single letter repeated over
the word would not give the required rank estimate. All such
rank errors vanish before the bottom or the replica limits.
The coordinates $U$ and $U+Q$ are independent and uniform,
and jointly read $(U,Q)$. For a balanced coordinate write $h_x$ for
the Busemann function of A, Section D3, normalized at the common origin.
Subadditivity on independent coordinates, followed by product additivity,
gives
\[
 -2t L_Q=h_x(U)+h_x(U+Q)\ \ge\ h_x(U,Q)
        =-t L_Q+h_{r_P(t)}(Q).
\]
Only coordinate rays and product flats are used here. In particular
the inequality follows by convexity of squared distance minus the
Euclidean squared norm on the flat of the two positive rays, followed by
scaling to infinity. It applies also before sending the common bottom
to minus infinity. The squared-distance inequality along $r_Q$ in A,
Proposition D.6, now gives
\[
 d(r_P(t),r_Q(t))^2\le t^2 L_P+t^2 L_Q+2t h_{r_P(t)}(Q)
                      \le t^2(L_P-L_Q).
\]
\end{proof}

For clarity, one may use only dyadic codes for the typical-set argument
by adjoining a uniform binary spectator, initially unread, of more bits
per copy than the log base two of the full alphabet. At rate $H(S)+o(1)$
from above, allocate equal cells within each typical fiber of the
statistic word and pool the remainders. Choose the excess in total log
count over the typical log count to tend to infinity, so the error
probability tends to zero. For two such representatives, or for the
original balanced coordinates, the proof of A, Lemma D.2, by Fano's
inequality and the conditional information bound gives a common
balanced approximate refinement at rate $H(S,T)+o(1)$. Apply
Lemma~\ref{lem:mixed-refine} twice. This proves the same reading
inequality
\[
 d(r_S(t),r_T(t))\le t\big(\sqrt{H(S\mid T)}+\sqrt{H(T\mid S)}\big).
\]
It also proves independence of representatives. Spectators may be
enlarged before comparison. In fact two codes for the same statistic
on disjoint unread spectators agree in the enlarged space by the
common refinement at the same limiting rate. Swapping the spectator
with any fresh copy therefore fixes the point. This gives support
on the original register in the stabilization of A, Section D1.
A reading of an original balanced coordinate is unchanged upon
removing the spectators by the product isometry. The argument
for flows from a common point is the convexity argument at the end of
A, Lemma D.2.

One can keep the spectator explicitly for the cluster reading used
in Section~\ref{sec:residual-descent}. In the section coordinates of
$L\to L/H$ attach it only to $L/H$. Take a balanced representative
for the cluster of the quotient coordinate and tensor it with the
full hot reading on $H$. Compare with the box reading extended by
the unread spectator. Grade using the same section and retain $H$.
The extra factor on the quotient side leaves this output of the
original box reading unchanged by tensorization, and the comparison
product gives the hot factor exactly. Fixed-section grading is
nonexpansive even on the uncapped representatives. Only the actual
capped marker requires independence of the section.

For the binning estimate of A, Lemma H.4, take dyadic bins at rates
strictly below the positive conditional entropies. At zero rate use one
bin. The random bin argument there gives asymptotic independence from
the opposite reading and approximate uniformity. Add independent
unread binary spectators, one per side, large enough to supply both
bin counts. Rebalance each bin on its own statistic and spectator by
changing a vanishing fraction of the labels. This makes the bin a
balanced statistic recoverable, up to vanishing error, from its own
reading. Its distance to that reading has the upper bound of
Lemma~\ref{lem:mixed-refine}, which suffices in the four-point
inequality there. For an independent pair the product of cardinalities
divides the enlarged total by the spare bits. Correct its joint
histogram on a vanishing fraction to obtain the exact product flat,
separately for each pair. This gives the same lower bound at every
positive common fraction of the amplitude, hence in the tangent cone.
All corrections occur before the cloud limit at fixed $k$. In
particular the number of spectator bits per copy can be bounded by
a constant times $1+\log |X|$ for the original one-copy alphabet
$X$. After removing the spectators, the reading bound involves
only the two conditional entropies and the amplitude. Its constant
is independent of $|X|$, including for mixed $X$.
The remaining arguments of A, Sections D3--D9, use the group
operations, the control rules and the metric inequalities. In
particular grading, conservation of length, the defect bounds and the
order calculus apply to the mixed groups and their subquotients.

\paragraph{Cyclic crossings and recentering.}
The anchor computations in A, Lemma H.2, use both crossings of
A, Lemma F.6. For cyclic groups of order $2^a\ell^b$ use first
the Chinese remainder isomorphism, which respects the two input
labels, their difference and each anchor. It therefore suffices
to do the crossings for cyclic prime powers. For digitwise
subtraction the two-apartment calculation there uses only the
coordinate forms and their difference over the prime field.
For ordinary subtraction, at the first joint stagger the two top
temperatures by equal positive offsets larger on less significant
digits. At the second joint use equal negative bottom offsets
smaller on less significant digits. In a sufficiently small
neighborhood of either joint the lower digits have the taps to
control the correction for the current borrow. The change between
digitwise and cyclic subtraction is thus a triangular sequence of
permitted permutations. Both resulting paths are locally geodesic.
Let the offsets decrease to zero at fixed word length, as in A,
Section F4. This proves both anchor formulas for mixed orders.
The use of Chinese remainders here is only for crossing on whole
registers. Steps with a prescribed low and high portion will always
use ordinary consecutive digit sections.

\subsection{Restriction to a cyclic group with an extra prime factor}
\label{sec:mixed-pad}
We use the insertion idea of Wang, Sections 5.3--5.5, especially
Lemma 5.5 and Proposition 5.8. His retained interval consists of
digits at a fixed odd prime. We retain a full binary interval
together with an odd factor above it. The binary interval alone
will give finite resolution. We give the construction and energy
estimate for this restriction so that all dependence on the odd
prime occurs inside the limit at fixed scale.

We keep the binary pad of A, Section E. The pad is the completed
space in which a finite interval of binary digits is enlarged by cold
digits below it and hot digits above it, with the localization and
cap conditions of A, Definition E.1. Write $[l,u]$ for the caps,
$T=u-l>0$, and $\rho_j$ for canonical restriction to $[-j,j)$.
A localized point is approximated by $\rho_j$ with exponentially
decaying error as $j\to\infty$. We use labels, dual to wires. A matrix
acting on wires acts by its inverse transpose on labels, in the
signed coordinates of M, Section 5.1.

For fixed integers $a,b>0$ and odd prime $\ell$ consider on each real
coordinate the label group
\[
 L=2^{-a}\mathbf Z/(2^b\ell\mathbf Z),\qquad N=2^{a+b}\ell .
\]
Only those cuts in the binary part that leave the extra digit whole
will be needed. In particular the positive portion includes the
extra digit. We do not require a linear action built from
base-$\ell$ digits or estimates uniform in the radix in A, Section E3.

\begin{lemma}\label{lem:extra-prime}
There is a nonexpansive restriction $\rho_{a,b;\ell}$ from the binary
pad to capped states on $L$ in each coordinate. It commutes with products
and intertwines every integral unimodular change of coordinates with
its action modulo $N$. In the full band convention of A, Section E8,
it is a residue and taking the further residue on the first $a+b$
digits gives ordinary binary restriction in macroscopic order.
For the variation field $f$ of A, Theorem G.12, it satisfies
\[
 \operatorname{Lip}(\rho_{a,b;\ell} f)\le\operatorname{Lip}(f),
 \qquad J(\rho_{a,b;\ell} f)\le J(f).
\]
Here $J$ is degree-normalized transport energy, computed with the
corresponding monodromy. These two inequalities hold before taking
the macroscopic limit.
\end{lemma}

\begin{proof}
All inner limits in this proof are at fixed $k,a,b,\ell$.
We work in the stabilized spaces after the cloud limit. The
auxiliary cutoff $j$ below is not a replica number. In particular
no finite cloud index must work for all $j$. Write $m$ for the
fixed number of real coordinates and $\mathcal S$ for a localization
scale in A, Section E1. The error estimates for localized inputs
hold for $j\ge C_1(\mathcal S+1)$ and for $j$ beyond both retained
endpoints. Constants in this inner argument may depend on the fixed
data and cap interval.
For $j>\max(a,b)$ take the cyclic group
$L_j=2^{-j}\mathbf Z/(2^j\ell\mathbf Z)$. Write its label as
$x+2^j z$ with $0\le x<2^j$ from the usual binary band and
$0\le z<\ell$. For a pad point $v$ take
\[
 v_j=\rho_j v\otimes c_u(z)
\]
on the list of coordinates. Use the ordinary digit sections to grade
first to the kernel $2^{-a}\mathbf Z/(2^j\ell\mathbf Z)$ of reduction
to the low digits and then to the quotient $L$. Call the result
$P_jv_j$. These grading maps are contractions even without caps
in these coordinates by A, Sections D6 and E1.

To check convergence, first use an approximant on a fixed smaller
binary band containing $[-a,b)$. Enlarging by more cold digits below
and more hot digits above leaves this answer unchanged. Indeed at
the top one can order the supplementary hot factors as the $\ell$
factor followed by the new binary factors. This relabeling is
within a single hot anchor, and the two successive discarded parts
remain separate product factors in the chosen sections. At the bottom
the added factors are among the discarded low digits. More explicitly
write the integer label at radius $j$ as
\[
 i=q+2^{j-a}(v_0+N t),\qquad
 0\le q<2^{j-a},\quad 0\le v_0<N,\quad 0\le t<2^{j-b}.
\]
At $j+1$ the label of the extended product can be taken to be
$d_-+2i+2^{2j+1}\ell d_+$, where $d_-$ and $d_+$ are the new cold
and hot bits. This simply relabels the upper anchor of size $2\ell$.
The new three coordinates are $d_-+2q,v_0,t+2^{j-b}d_+$.
Thus the retained coordinate and the answer for this product
are unchanged. Consecutive canonical binary approximants differ
under extension by at most $C_2 e^{-c_2 j}$, by localization and
contraction. Summing the resulting geometric series gives
\[
 d(P_jv_j,\rho_{a,b;\ell}v)\le C_3 e^{-c_2j}.
\]
This proves convergence on localized points and hence on the
completion by contraction. The limit is nonexpansive and tensorizes.

\paragraph{Carries and caps.}
We verify that one can replace $v_j$ by genuinely capped states for
the cyclic law of $L_j$, with exponentially small error on localized
points. The lower cap already holds by A, Section D4, since it is
independent of the group law. For the upper cap apply the Reynolds
projection there. A translation controlled by fresh hot labels acts
on $x$ by a controlled translation modulo $2^j$. On $z$ it acts by
a controlled translation plus the carry from $x$. Compute that carry
first, before updating $x$. Replace $x$ in the carry calculation by
its digits in $[\lfloor j/2\rfloor,j)$. Conditional on every control,
this changes the answer on a fraction $O(2^{-j/2})$ of labels, with
a constant depending only on dimension. The replacement gate fixes
the product with the high binary half split off hot. Localization
allows this splitting with exponentially small error.

Here is a useful justification for discarding the exceptional set.
A translation of the last register by an error $E$ depending on the
other labels fixes the product with that last register cold by the
lower control rule. Heat the register to $u$, comparing the two
flows which read $z$ and $z+E$. Their conditional entropies in both
directions are at most $H(E)$. The reading inequality gives displacement
at most $2T\sqrt{H(E)}$. For a nonzero error on a fraction at most
$p_j\le 1/2$ the bit recording an error costs at most
$p_j(1+\log(1/p_j))$ nats and the error value costs at most
$p_j m\log\ell$ more. Thus the displacement is at most
\[
  C_4 e^{-c_4j}
   +2T\sqrt{p_j(1+\log(1/p_j)+m\log\ell)},\qquad
  p_j=C_m2^{-j/2},
\]
for sufficiently large $j$, including the cost of splitting the
high binary portion and restoring it. This estimate is uniform in
the number of pool labels and in the translation function, since
we conditioned on the entire pool. Each finite fixed-set projection
in A, Section D4, is the barycenter of that orbit. Its distance
from $v_j$ satisfies the same bound by convexity. Write
$\widehat v_j$ for the limiting projection. The projected input
has both caps, and its distance from $v_j$ tends to zero. Applying
A, Theorem D.9, and taking the limit in the fixed retained register
proves the cap assertion.

For an integral unimodular matrix $g$ on labels the new coordinates are
\[
 x'=gx\bmod 2^j,\qquad z'=gz+\lfloor 2^{-j}gx\rfloor\bmod\ell .
\]
The floor is componentwise. For fixed $g$ the exceptional set in
truncating this carry as above is contained in strips of width
$O_g(2^{-j/2})$ in the unit cube about finitely many hyperplanes.
The same estimate holds on the grid, by counting along any coordinate
with nonzero coefficient in the row. Since $g$ permutes the last hot
register, the preceding argument gives exponentially small discrepancy
from the separate actions. The cyclic action preserves the grading
flag. Equivariance on capped states and A, Theorem E.6, thus give
exact equivariance of the limiting restriction. Density extends this
to the entire pad.

In particular for a fixed finite set $\mathcal G$ of transition
matrices one can use a common error
\[
 e_j=C_{\mathcal G}\left(e^{-c j}
     +\sqrt{(1+j+m\log\ell)2^{-j/2}}\right)
\]
in the cap correction and the comparison between cyclic and
separate actions. Here and in this proof the constants may be
increased at fixed scale. The first term uses splitting by
localization, with $j$ sufficiently large relative to $\mathcal S$.
The second uses the strip estimate for each row of each $g\in
\mathcal G$. The size of $\mathcal G$ and the norms of its entries
are fixed as $j$ tends to infinity.

\paragraph{Order on the full bands.}
Take $j\to\infty$ before $k\to\infty$. On the representatives
$\widehat v_j$, length differences are the ordinary ones because the
extra hot terms cancel. The same is true of the identity and sign
defects between two localized points. Indeed use the difference shear
or sum shear on the two labels, and compute the entropy of the transformed
target coordinate. The integral shear just considered acts to exponential
accuracy as the ordinary binary shear and the separate shear on the
two hot factors. The latter fixes their product. The Busemann functions
of the target have Lipschitz constants $O_{k,\ell}(\sqrt{j+1})$, which
absorb the exponential error. This also proves the assertion for
any given integral shear at each $k$, even with entries depending on
$k$. The full-band representatives consequently give the same objects,
arrows and relative lengths for the binary pad calculations of A,
Section E8. In fact the error in each comparison of defects is at most
$C_m\sqrt{2j\log 2+\log\ell}\,e_j$ from the two Busemann functions,
with a possible change of constant for the fixed shear. Its inner
limit is zero at each $k$. On the retained group the same argument
uses $\sqrt{m\log N}$ times the metric error. In particular no choice
of a common cutoff as a function of $k$ is implicit. Applying the
two gradings gives the stated restriction
in this order. For the further dyadic quotient, take that quotient
directly on $L_j$ after the low cut. It discards the last hot factor
and gives the usual dyadic restriction in the limit. Transitivity
in macroscopic order follows from A, Section D7. This argument uses
no exact transitivity assertion about finite gradings.

\paragraph{Transport energy.}
We give details because small error in the values alone would not
bound the energy. Choose a primitive on each finite target invariant
under all label permutations, as in A, Sections C8--C9 and E9. There
are two monodromies on that target. Call the primitive $\omega_j$.
On a triangle $K$ the oriented energy is
$J_K(v)=E_K(v)+\omega_j(v|_K)$, where $E_K$ denotes Dirichlet
energy and $|\omega_j(v|_K)|\le E_K(v)$. The separate action on
the binary and last hot coordinates gives a field $f_j$ with
local value $(\rho_j f)\otimes c_u(z)$. Its total energy equals
$J(\rho_j f)$ by passage to a finite trivializing cover, product
additivity and division by the degree. For the cusps this uses
cutoff at fixed $j$ as in A, Section E9. In particular
$J(f_j)\to J(f)$ by A, Theorem E.15. We construct capped fields $F_j$
for the \emph{cyclic} action on $L_j$ whose energies have the same
limit and which are locally uniformly close to $f_j$.

Use a finite cover by flat charts on a compact core. In each cusp use
a strip of bounded real width in the upper half-plane, split into
overlapping charts with bounded real coordinates modulo the period.
The transitions belong to a fixed finite list. Up to height $2j^2$
the carry and cap errors above are uniformly exponentially small in
$j$. In fact a local Hodge-orthonormal frame and its inverse have
norm at most a power of the cusp height in such a strip. This also
follows by integrating the bound on the nonunitary part of the
connection in A, Theorem G.12, along paths of hyperbolic length
$O(1+\log y)$ to height $y$. The localization scale is consequently
$O(k+1+\log j)$ by A, Theorems G.9 and E.6. This suffices for the
splitting at $j/2$ and the preceding bound $e_j$ throughout the
truncated surface for all large $j$ at this fixed $k$.

Use the local Reynolds projections of $f_j$ and transport them to
a common chart by the cyclic transitions. On overlaps they differ
by exponentially little, because the capped representatives differ
from the separate ones by this amount and the two transition actions
agree to this accuracy there. Glue by the CAT(0) barycenter with
a partition of unity, periodic in each cusp with derivatives
$O(1+y)$ in the hyperbolic metric. The result is a section for the
cyclic action. Its values remain capped by convexity. Its Lipschitz
bound is at most the original one plus $o(1)$ on the truncated surface.
Indeed with weights fixed use contraction for the barycenter. When
the weights vary, transport the excess weights between the points
at cost bounded by their diameter times the total variation of
the weights, using the Wasserstein-$1$ barycenter inequality of A,
Section C1. To quantify this, write $\chi_i$ for the weights,
$v_{j,i}$ for the projected chart values transported by the cyclic
transitions, and $V_j$ for their barycenter. On an overlap their
diameter is at most $C e_j$. For a unit tangent vector $\xi$,
at points of metric differentiability,
\[
 |dV_j(\xi)|\le \sum_i\chi_i |dv_{j,i}(\xi)|
          + C e_j\sum_i |d\chi_i(\xi)|
 \le |df(\xi)|+C'e_j(1+2j^2).
\]
The first term couples equal weights in a common chart and uses
that each transition is an isometry. The second moves surplus
mass within the overlap. The estimate follows first on difference
quotients and then in a countable dense set of directions, as in
A, Section C7. The corresponding local Lipschitz bound holds
everywhere. Set $\sigma_j=C'e_j(1+2j^2)$. With $L_k$ the
Lipschitz bound of $f$, the Dirichlet energy on a fixed compact
triangle exceeds that of $f$ by at most
$C\,\operatorname{area}(K)(L_k\sigma_j+\sigma_j^2)$.
Even if $L_k$ is exponential in $k$, this tends to zero at fixed
$k$.

On $j^2\le y\le 2j^2$ interpolate to the constant hot point at a
fraction linear in $y/j^2$, and keep it constant thereafter. Distances
to that point are bounded by $C T\sqrt{m(2j\log2+\log\ell)}$
by the cap bounds of A, Section E1. Since the hyperbolic derivative
of the cutoff is at most $2$ and the strip has area $O(j^{-2})$,
the energy of the whole collar is bounded by
\[
 \frac{C}{j^2}\big((L_k+\sigma_j)^2+T^2 m(2j\log2+\log\ell)\big).
\]
For fixed $Y$ and $j^2>Y$, the region $Y<y<j^2$ contributes
at most $C(L_k+\sigma_j)^2/Y$. For $f_j$ the whole tail above
$Y$ costs at most $CL_k^2/Y$. These estimates apply to oriented
energy with an additional factor of two.

Fix any subsequence and take a nonprincipal ultralimit on it,
based at $(\rho_j v_*)\otimes c_u$ for one fixed pad point $v_*$.
The map $v\mapsto[(\rho_j v)\otimes c_u]$ is isometric by binary
convergence and the product isometry. On a fixed compact triangle
both sequences $f_j,F_j$ converge to the image of $f$ in this
chart, also along every converging sequence of domain points,
by the uniform discrepancy and Lipschitz bounds. The upper bounds
on the Dirichlet integrals and lower semicontinuity from A, Section
C7, force convergence of both integrals to $E_K(f)$. These are
therefore strong approximations in A, Proposition C.17. Applied
on the triangle with the \emph{same} $\omega_j$ this gives equality
of their limiting primitive integrals. We do not identify the
two bundles on an entire fundamental domain. For each compact
truncation we sum over a finite triangulation in the charts, then
use the tail bounds to get
\[
 \limsup_{j\to\infty}|J(F_j)-J(f_j)|\le C L_k^2/Y .
\]
Indeed the comparison holds on every subsequence. Sending $Y$
to infinity at fixed $k$ gives $J(F_j)\to J(f)$.

Finally grade $F_j$ by $P_j$. The maps of the grading flags are
equivariant for cyclic monodromy. Grading does not increase total
energy by A, Sections D5--D6, applied on a finite trivializing cover
and divided by its degree. One may truncate cusps there as in A,
Section E9. The retained fields converge on compact sets to
$\rho_{a,b;\ell} f$ with fixed monodromy modulo $N$ and locally
uniform Lipschitz bounds. Here the target and a cover trivializing
its action modulo $N$ are independent of $j$. On that cover use
a single invariant primitive on the retained target. Lower
semicontinuity on compact pieces, degree normalization and exhaustion
using nonnegativity give
\[
 J(\rho_{a,b;\ell}f)\le\liminf_j J(P_j F_j)
 \le\lim_j J(F_j)=J(f).
\]
The Lipschitz inequality follows directly from contraction. Both
constants are exactly one for each scale. This is the estimate
used when $k$ later varies.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:mixed-transport}}\label{sec:mixed-transport}

\begin{proof}[Proof of Theorem~\ref{thm:mixed-transport}]
We prove the two-measurement assertion directly using the estimates
in M for the Hodge flags at a fixed point. The finite group in M,
Section 5.1, is dyadic. The estimates we need from the proof are
the following. Cusp extraction in M, Section 9.3, requires a resolved
flag interval, a tempered frame on the rescaled cusp and equivariant
restriction. Preparation in M, Sections 10--11, requires bounded
generator rank and normalized log dimension, a specializing disk,
and the two anchor and transport estimates. The window and volume
calculations in M, Sections 12--13, use clipped operands of bounded
format, a common arithmetic presentation and coefficient slopes.
We verify these conditions below and give the resulting probability
and length bounds. The only finite subgroups prescribed before
sampling are the two to be measured. The flag arrows are consequences
of the chosen states, so sampling incurs no union over rows or columns.
We give the dependencies in the order in which the estimates
are needed. The geometric presentation, rank bounds, flag ranges
and $B,C,\nu$ are fixed as $k$ varies. In particular
\[
 \frac{\log N}{r}=\frac{(a+b)\log 2+\log\ell}{r}
    = B+C+\nu^{-1}+o(1).
\]
The normalized log cardinalities of any fixed number of the
wires, their subgroups and quotients are bounded in these data.
The number of generators of each such group is bounded as well,
by the fixed rank of the ambient group. The constants in the
following macroscopic estimates may depend on these bounds and
on a fixed finite test prescription. We indicate separately the
quantities allowed to depend on $k$ before taking a limit.
We use the binary field estimate A, Theorem G.12, the meromorphic
transport estimate A, Theorem C.29, and the bridge inequality A,
Proposition A.12. The fixed odd-prime transport theorem of Wang
is not an input.

\begin{center}
\small
\begin{tabular}{@{}p{0.26\linewidth}p{0.68\linewidth}@{}}
\toprule
Stage & Dependence of the choices and estimates\\
\midrule
Geometry & Fix the blocks and $E$. Choose the resolution bounds
for $B,C$ independently of $\nu$.\\
Scale $k$ & Fix $\ell,a,b$ and the data field for a finite list.
The cyclic cutoff $j$ tends to infinity at fixed scale in
Lemma~\ref{lem:extra-prime}.\\
Cloud $B'$ & Sample common data for both measurements. Take
$B'\to\infty$ at fixed $k,n$ before bounding the supremum over
dyadic replica counts $n$.\\
Realization & Fix the embeddings and local functionals, then
the grids. Choose $\eta$ and a successful $n$ above the required
thresholds for the comparison in question.\\
Lengths & Send $k$ to infinity at fixed time $u$ and accuracy
$\xi$, then $\xi$ to zero and finally $u$ to infinity.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Realization over one fixed field.}
Use the pencils and subquotients of M, Lemma 8.1 and Proposition 8.2.
Recall the construction for this input. Passing to affine space
bundles, using products with $\mathbf G_m$ and
$(\mathbf P^1\times\mathbf P^1)\setminus\operatorname{diag}$ and
cutting by affine hyperplanes gives a subquotient of twisted
middle cohomology of a smooth affine variety of positive even
dimension. One can first combine the different summands by the
product and hyperplane construction at the end of M, Lemma 8.1.
For a compactification with normal crossings boundary the central
divisor of the pencil contains two copies of the compactification.
The difference of the copies gives compactly supported cohomology
in the central fiber. M, Proposition 8.2, embeds this in the limiting
vanishing summand. Duality gives the required quotient. Its construction
of the member at parameter one gives integral Hodge generators from
cycles, spanning after monodromy, with dual generators by polarization.
The tensor construction there supplies Tate twists. After the fixed
power substitutions, the local monodromy at the chosen cusp is
unipotent. Take all fixed algebraic choices, the conjugate data and
$i=\sqrt{-1}$ over $E$.

For simultaneous levels we record why this uses one extension.
Pullback, products, the cycle maps, restriction and the map from
the central fiber to nearby cohomology are available with every
finite constant coefficient ring over characteristic zero. For
the last map use proper base change and the adjunction to the
punctured line after killing finite-level inertia by a power
pullback, as in the arithmetic specialization in M, Section 8.1.
They agree with the integral Betti maps in the fixed markings.
Different choices of compatible roots differ by inertia, trivial
on the final subquotient. All rational projectors and changes of
lattice in this fixed calculation have fixed denominators. One
may pass first to the completed lattices and invert the prime for
these rational maps, then intersect rational subspaces with the
lattices and take torsion-free quotients. This gives compatible
arithmetic chains at $2$ and $\ell$, since saturation commutes
with flat extension and the integral Betti comparison identifies
the rational subspaces. At all sufficiently large $\ell$ the
fixed denominators are units. At two clear the fixed denominators
and enlarge $E$ once if necessary to preserve the chosen lattice.
Explicitly, for the fixed cleared map $f$ from the induced lattice
to the chosen one, take the product with a cold anchor on the
target wires and take the quotient residue along
$(x,y)\mapsto f(x)+y$, as in M, Section 8.4, p.~62. This implements
pushforward by $f$ in the arithmetic diagram. The isogeny has
kernel and cokernel of bounded order on the levels used, so has
no cost in normalized size by M, Lemma 5.1. This operation never
requires inverting an even denominator modulo a power of two.
The Chinese remainder isomorphism now gives the arithmetic
instructions at $N$. The order of a power pullback at a particular
level need not be bounded. Its roots belong to the varying data,
not to the fixed field of definition of the subquotient. Take all
lifts of the packets under every enlargement of the data field.

\paragraph{Flags on the new band.}
Use the ordinary binary Hodge grid. Form the pad objects of M,
Sections 9.1--9.2, and at the final restriction use
Lemma~\ref{lem:extra-prime}. We verify the finite resolution needed
in that proof. On the interval between the extreme flag objects
in lattice coordinates, restriction to the binary band $[-a,b)$
retains their full length difference by M, Section 9.2c. This holds
once $B,C$ exceed the fixed resolution bound including the finitely
many weight shifts. The restricted mixed band has this binary band
as a further residue. In each grading the two increments between
ordered inputs are nonnegative and sum to the original increment.
Consequently the mixed restriction already retains the full
difference. A, Lemma D.13, therefore preserves lattice operations
and length differences throughout the interval.

For explicitness, in using this interval lemma the full-band meet
and join are still those of A, Section E8. The comparison of
two full representatives is a difference shear followed by grading
in the resulting product coordinates. The carry estimate in
Lemma~\ref{lem:extra-prime} replaces that shear by the binary shear
and a shear on two hot factors with exponentially small error.
In the split coordinates grading tensorizes, leaving one hot factor
on each output. Coordinate subspace gradings likewise tensorize.
Thus these comparisons and their length differences agree with
the binary full-band computations. Integral changes of basis
intertwine the restriction, including the shears used in M,
Section 9.2d. For weight $m$ use first A, Theorem G.9(3), identifying
$W_{00}$ with two real markers in full-band order. The shift by
the weight and then our restriction preserve this equality in
order, hence give vanishing normalized distance. For the actual
shifted markers insert the binary step at $m/2$ on the large inner
representatives, with the extra digit hot. By A, Section E8, the
distance cost of this second replacement before division by $\sqrt r$
is bounded independently of $k$. In the ordinary digit sections,
the part above $b$ is entirely hot, so regrouping those digits to
leave $\ell$ at the top of the retained band gives precisely the
asserted step. The two gradings are contractive even on these
uncapped comparison steps. Rounding the threshold costs $O(1)$
in squared distance.

It follows in M, (5.3), that the right endpoint for size is
$C+1/\nu$ in place of $C$. The additive constant comes from this
marker, and all differences have just been preserved. In particular
the row and column assertions follow from the integral shear argument
of M, Section 9.2d. The weights and both flags are respected because
$w\ge0$ and the indices of $Y$ lie in $[0,h]$. The low subgroup
in the row assertion is already in the binary residue and lies in
the cold tail of M, Theorem 5.2(1), for $B$ sufficiently large.

For the rational subspace calculation in M, Section 9.2d, the
auxiliary flag with all intermediate steps equal to the subspace
belongs to the same interval. Its meet and join computations thus
survive. The lattice changes use M, Lemma 5.1, as above. The cusp
extraction in M, Section 9.3, uses the same rescaled frames and
exponential perturbation bound on the pad. Its last restriction is
contractive, equivariant for integral monodromy and admits exactly
these subspace calculations. Hence on the circle $|z|=\exp(-C_0k)$,
for fixed $C_0$ sufficiently large, the residue along the realizing
chain agrees to vanishing distance with the desired fixed Hodge
state. This is uniform in the phase and all continuations since
monodromy preserves the chain and acts trivially on its output.
The energy estimate required for these seed fields is precisely
A, Theorem G.12, after Lemma~\ref{lem:extra-prime}.

\paragraph{Finite arithmetic covers.}
Use the calculation of M, Sections 10--14, with constant deformation
in the auxiliary variable $s$. Only the cusp variable $z$ moves.
For the frame torsor of M, Section 11.1, take the simultaneous
level $N$ over the fixed punctured line. Its degree is at most
$N^{d^2}$ for a block of rank $d$, and the rectangular identity
of that section uses the diagonal idempotent of a finite torsor
and works for this group. The logarithm of a common denominator
of Puiseux exponents is $O(\log k)$ by taking the product of the
orders of the bounded list of frame groups. Constants here may
depend on $\nu$.

We check the coefficient slopes of M, Proposition 11.2. At an
ordinary vertex the residual inertia is trivial. At the puncture
the fixed unipotent monodromy has order $1$ or $\ell$ on its
reduction for $\ell>d$. Take initial disks avoiding all other
punctures, with total weighted logarithmic loss bounded by the
heights of the fixed data. At finite places apply
Proposition~\ref{prop:marked-radius} to the level-$\ell$ torsor.
The extra weighted logarithmic cost is
\[
 O_d\!\left(\log\ell+
   \sum_{p\ne\ell} v_p(|\mathrm{GL}_d(\mathbf F_\ell)|)\log p\right)
 =O_d(\log\ell).
\]
For the separate $2^{a+b}$ factor use A, Section H7a, at all
places, starting with the fixed level-two cover. Its total
cost is $O(1+a+b)$. Restrict the two markings to the smaller of
their radii at each place. Their product is the desired marking.
No growing root extraction precedes either estimate.

The remainder of M, Proposition 11.2, now gives the same bound.
In detail, on the marked disks the fixed-level frame functions
are meromorphic in the root coordinate. Cauchy bounds there give
an offset depending on the frame at fixed $k$ and a slope bounded
by the logarithmic radius loss, allowing a summable further decrease
of radii. Outside finitely many places at fixed $k$ use integral
simple-root charts. For a divided derivative of order $j$ on an
exponent $q$ of denominator dividing $e$, the coefficient
$\binom qj$ is integral at $p\nmid e$, and its positive log norm
is at most $2j\log |e|_p^{-1}$ at $p\mid e$. The archimedean
bound uses the ordinary Cauchy estimate. Thus the matrices and
inverses with mode count $D$ have coefficients of exponent $q$
bounded in positive log norm by
\[
 b_v+a_v(q+m_0),\qquad m_0=O(D)+O_k(1),\qquad
 \sum_v n_v a_v=O(1+\log k).
\]
Take $m_0$ beyond the combined pole bound by at least the maximum
derivative order, which is $O(D)$. This absorbs the derivative
cost also for negative $q$. Here $q\ge-m_0$, $n_v$ are normalized place weights, and the
summable offsets $b_v$ are independent of the cloud and replica
counts. Indeed only the fixed vertex differences and translations
occur to powers of order $D$, while the frame functions occur a
bounded number of times. There is no $s$-dependence requiring
a two-variable radius estimate.

\paragraph{Calibration on the mixed register.}
Here are the estimates needed in M, Sections 10--11. They apply
for any admissible data and grid at a given scale. The selection
below will then use these estimates for the sampled grids.
The lower and upper digit counts in log cardinality per real
coordinate are $a\log 2$ and $b\log 2+\log\ell$.
The recentering comparison of M, Lemma 10.3, uses at most one
borrow per cyclic quotient generator, irrespective of its order.
For at most $m$ such generators the two subtraction readings
determine one another with a correction of entropy at most $m\log 2$.
At a bounded amplitude the reading inequality therefore gives
$O(\sqrt{m/r})$ in normalized distance. This applies at each of
the bounded number of changes of section in M, Section 10.2.
Its preparation by flows, averaging and grading uses the same
number of operations for a given accuracy, since all input
distances to the anchors are bounded by the normalized log
cardinality estimate and the caps. The ideal shear matrices on
compact charts are fixed integral matrices of full rank. Their
images contain the multiples of $2^j$ for a fixed $j$ by the
adjugate identity, since $\ell$ eventually divides none of the
finitely many nonzero determinants. Thus discarding $j$ binary
low digits gives the independent uniform readings of M,
Section 11.6, including the entire top factor. The distance cost
is $O(r^{-1/2})$ in signal units. Indeed each coset fixes only
conditions modulo $2^j$, so each allowed low word occurs with
every remaining word. The cost of deleting these bits is at
most the fixed amplitude bound times $\sqrt{m j\log 2/r}$.
The two shears in A,
Proposition H.10, use the identical bounded kernel estimate,
and the simultaneous step readings before and after a fixed
integral shear have bounded conditional entropy in either direction
by bounded carries at the dyadic cut. The proof of that proposition
on complex charts uses the energy bound above and the template
and binning arguments of Appendix~\ref{sec:mixed-entropy}. At the
cusp the logarithmic radius cost $O(k)$ multiplies $o(kr)$ in raw
energy units, still giving $o(k^2r)$ for the squared oscillation.
Thus the distances to the anchors needed for the calibration are
unchanged with the new upper log cardinality. If one uses a
one-sided band for the profile, one can also first take the
ordinary binary subband and use the full size to determine the
remaining hot part.

In detail let $B'$ be the cloud index, $n$ the dyadic replica
number, $\lambda=(nB')^{-1/2}$ and $R=k\sqrt r$ as in M,
Section 11.1. The field of A, Theorem G.12, has Lipschitz bound
$\exp(O(k))$ and energy $o(r/k)$ times the area, in the units of
A, Section D2. The area is fixed. Lemma~\ref{lem:extra-prime}
preserves both upper bounds for every mixed register. Thus after
multiplication by $k^2/2$ the raw energy is $o(kr)$. For the
holes at the successive vertices take radii $\exp(-C_h k)$,
with $C_h$ larger than the fixed separation and Lipschitz
exponents, as in A, Lemma H.9, (H6). The bound is on the energy
divided by the degree of the cover. Each vertex contributes at
most that degree many lifts, so the cutoff error after division
is bounded by the corresponding estimate for the fixed number
of vertices. In particular choose $\varepsilon_k>0$ tending to
zero so that the normalized raw hole energies are at most
$\varepsilon_k kr/2$. This choice uses the grids, and works for
both packets and all phases, by the uniform separation and area
bounds. It needs no rate of convergence for the grid energy.

Choose a dyadic parameter $0<\eta\le1$ and a power of two $D$
with $\eta\sqrt r\le\lambda D<2\eta\sqrt r$ once $B'$ is sufficiently
large at fixed $k,n,\eta$. For any finite phase net use M,
Section 11.4, to realize all the lifted hole energies with bound
$\varepsilon_k kr$ at every sufficiently large dyadic $n$. The
size of the cover and of the net can affect this threshold.
Meromorphic transport in A, (C7) and (H7), bounds the leakage
per register dimension and per mode in the units of M,
Lemma 11.4, by
\[
 C_1\left(\frac{\varepsilon_k kr}{R\lambda D}
                    +\frac{k\lambda D}{R}\right)
 \le C_1(\varepsilon_k/\eta+2\eta).
\]
The number of steps in each loop is bounded. The estimate uses
the maximum over phase samples, without a sum over the net.
The permutation errors of M, Section 11.5, enter separately,
without a factor $1/\eta$. In M, Section 11.6, the harmonic
measure of the inner circle from the fixed comparison point is
of order $1/k$. The ideal tangent lower bound and the inner
root mean square have this same factor, so the outer error
$O(\eta/k)$ becomes $O(\eta)$. This gives the estimates of M,
Lemma 11.1, for a sufficiently slow decrease of $\eta$. In
particular, at fixed $k,\eta$ the phase mesh can be chosen
before $n$ by M, Section 11.3. All the new finite label
operations here are permutations or products, and the same
logarithmic dimension bounds control the clipping and
continuity estimates. No finite mesh or cover size multiplies
the leakage bound.

\paragraph{Concentration of the volume tests.}
In the endpoint construction of M, Section 13.1, split each
alphabet at a common temperature into its two prime-power factors.
Use the two-coordinate midpoint construction on each nontrivial
factor over the field of its replicated size, with a scalar other
than zero and one. The sizes grow at fixed $k$ through the cloud
limit. Product isometries recombine the midpoints. Equalize the
auxiliary lists of temperatures separately by prime, keeping
the mode registers at the origin. This at most doubles the number
of groups. Their total log dimension remains $O(rnB')+o_{B'}(B')$
for replica number $n$ and cloud parameter $B'$ at fixed $k,n$.
The endpoint coordinate changes are permutations. For the tensors
of M, Section 13.3, use the dimension recovery and choice of hub
position in M, Section 13.4, pp.~118--119. The bridge estimate there
uses A, Proposition A.12, which permits arbitrary dimension, retaining
the same treatment of places above two. Thus the only new
finite-place slope is already included above. The replica doubling,
binary sector choices and Fourier windows in M, Section 12,
keep their original sizes. In particular, if $d$ is the common
register dimension, $\limsup_{B'}\lambda^2\log d=O(r)$ at
each $k,n$, with constant independent of $n$. The estimate uses
log dimensions, including $O(\log\ell)$ per original label,
and the polynomial mode dimensions contribute zero in this
limit. The powers and padding in the bridge thus cost
$O(\sqrt r)$ per copy at the hub displacement $\sqrt r$.

Take $\alpha=1/2$ and fix $3/4<\beta_-<\beta_+<1$ in M, (10.1).
Write $S_0=k^\beta$ for the second logarithmic radius,
$\beta_-\le\beta\le\beta_+$, and $P$ for the window count of
M, (12.1), so $P\ll k/S_0$ for fixed window parameters. Let
$\delta_k$ be the smaller packet mass. All constants and roots
for any retained finite list are included in one data field at
$k$, independent of $n,B'$. In particular the Fourier calculation
in M, Section 13.3, needs roots for the fixed branch cover and
the endpoint permutations have entries zero and one. Use all
packet lifts. If the same place occurs twice, the disjoint
allocation of M, Section 13.4, costs only a bounded factor in
mass. Let $A_k=1+\log k$ and let $B_k$ bound the sum of the
weighted offsets $b_v$ for this prescription. The slope sum,
including the extra marking, is $O(A_k)$. We have
$A_k/\delta_k\le k^{1/2}$ eventually by the packet hypothesis.

To make the uniformity precise, at fixed $k,n,B'$ take tensor
powers to infinity at each hub position and then move the hub
to infinity. In the proof of M, Proposition 13.1, the contribution
of the bridge after division by $R$ is $O(\sqrt r/R)=O(1/k)$.
The coefficient contribution in M, (13.7), and the subsequent
two-circle estimate is bounded after this division by
$O(\lambda B_k/R+A_k/S_0)$, with the normalization over the
whole data field. The same slope bound gives discarded mass
$O(A_k/S_0)$. Thus for one volume test in one packet the sum
of discarded probability and expected absolute error from the
common target on retained places, divided in the latter term by
$R$, is bounded by
\[
 \frac{C_2}{\delta_k}
       \left(\frac1k+\frac{\lambda B_k}{R}+\frac{A_k}{S_0}\right)
       +o_{B'\to\infty;k,n}(1)
\]
for the fixed prescription. The last term allows the vanishing
tag costs and initial indices of M, Sections 13.3--13.4.
No growth bound on $B_k$ is required. First let $B'$ tend
to infinity at fixed $k,n$. Only then take the supremum over
dyadic $n$. The result is $O(k^{1/2}/S_0)$. Constants for
a fixed test can depend on its prescribed accuracy, mode
parameter and thresholds. The cloud threshold itself may
depend on $n$.

\paragraph{One choice for the two measurements.}
Here are the quantifiers of the selection in M, Section 14.
Use the fixed cusp chain as the sampling residue in M,
Section 10.1. Its specializing W disk is constant, equal to the
fixed flag state at the chosen grid (M, Section~10.1 and Section~11.7, p.~103). Cusp extraction gives the
first approximation there uniformly, and the oscillation of this
disk is zero. The two subgroup residues are further arithmetic
measurements at its center. Prescribe both, including all the
quotient readings needed to recover their lengths. Start with
finite prefixes of the countable lists of rational exponents,
integer reading times, positive rational accuracies, inner radius
exponents, rational thresholds and dyadic mode parameters in M,
Section 14.1. Keep every combination in the prefixes. The
prescriptions precede the choice of embeddings and grids.

Use one sample of embeddings and local functionals for all $n$
at each $B'$, with the rescaling of M, Section 13.4. Call a level
successful when, off a set of phase pairs of measure at most
$\tau$, all retained errors are at most $\tau R/P$ for their
respective windows. Count missing tests as failures. For any fixed
finite list $\mathcal F$ take the maximum of the offset bounds
$B_k$ over that list. Write $p_{\mathcal F}(k,n,B',\tau)$ for
the failure probability. At fixed $k,n$ Markov's inequality
at $\tau R/P$ costs $P/\tau$ on normalized expected error
and also majorizes the loss from discarded places. Union over
both packets and the list, then Markov's inequality at phase
fraction $\tau$, give for $0<\tau\le 1$
\[
 p_{\mathcal F}(k,n,B',\tau)
 \le \frac{C_{\mathcal F} k^{1-\beta_-}}{\tau^2\delta_k}
 \left(\frac1k+\frac{B_k}{k\sqrt{r n B'}}
                  +\frac{1+\log k}{k^{\beta_-}}\right)
 +o_{B'\to\infty;k,n,\mathcal F,\tau}(1).
\]
Here $P\ll_{\mathcal F}k^{1-\beta_-}$.
The constant outside the parentheses is independent of the
data field, prime and replica number. The offsets and the
threshold for the final error may depend on the prime.
Since $k=\lceil\ell^\nu\rceil$ and $\delta_k\ge k^{-1/2+\epsilon}$,
we obtain, increasing $C_{\mathcal F}$ if necessary,
\[
 \sup_{n=2^i}\limsup_{B'\to\infty}
  p_{\mathcal F}(k,n,B',\tau)
 \le C_{\mathcal F}\tau^{-2} k^{3/2-2\beta_-}.
\]
This is M, (14.1), with the mixed-level slope sum. The exponent
is strictly negative. For the first $m$ choices in each finite
range take $\tau=1/m$ and include $\eta=2^{-i}$ for $0\le i\le m$.
Choose increasing cutoffs $k_m$ so that for $k\ge k_m$ these
prefixes are available and the right side is at most $1/2$.
Using the largest such stage up to $k$ gives a prefix size
$m(k)\to\infty$ without a bound on $C_{\mathcal F}$ as the
lists grow.

At this fixed $k$ take the limiting law along the cloud ultrafilter
of the success indicators on $\{0,1\}^{\mathbf N}$. Each tail
union of successes has probability at least $1/2$, since it
contains a single success event of at least that probability.
Continuity from above gives probability at least $1/2$ of
infinitely many successes. Choose a point of support there.
Each fixed cylinder about it has positive limiting probability.
Intersect that cylinder with the corresponding finite prefix
of the template conditions of Appendix~\ref{sec:mixed-entropy},
whose probability tends to one. At $B'$ take the longest
simultaneous prefix of length at most $B'$ with nonempty
intersection of positive probability, allowing length zero.
Its length tends to infinity along the cloud ultrafilter. This
realizes the same admissible sample with unboundedly many
successful replica numbers. Each embedding is fixed along the
ultrafilter because the field at $k$ is finite. No independence
of the levels is used.

The embeddings and local functionals just obtained are common
to the two measurements. The following choices of replica number
and phases may be made afresh for each fixed distance comparison,
since the distance to be recovered is independent of them.
Now form the grids and choose rational $\beta$ in the retained
lists tending to a common generic exponent outside the countable
exceptional sets of M, Section 9.1. For a fixed reading time $u$
and accuracy $\xi>0$, let $1/\eta$ grow through powers of two
no faster than $2^{m(k)}$, $\varepsilon_k^{-1/2}$ and the two
allowed growth bounds in M, Lemma 11.1. Each bound tends to
infinity. Hence $\eta+\varepsilon_k/\eta\to0$. Choose a common
successful $n$ above the two realization thresholds. For this
$n$ the required finite-cloud success events hold along the
same ultrafilter. The root mean square error $\xi+o(1)$ in M,
Lemma 11.1, excludes at most $1/4+o(1)$ of the phases in each
packet at threshold $2\xi$, averaging over branches and the
second angle as in M, Section 14.3. Together with the exceptional
fraction $\tau$ this still leaves common phases. Use those phases
at the finite indices and pass to their ultralimit on the compact
cover at fixed $k,n$. The continuity statements of M, Sections
11.3 and 13.2, apply to these phase sequences.

\paragraph{Error in the two lengths.}
Fix $u,\xi$ as above. In the cloud limit let $L$ bound the support
radius of the scaled relative laws in M, Section 13.2, and let
$q_*$ bound the number of block rows of each test in Section 13.3.
Both can be fixed before choosing $\eta,n$. Indeed clipping uses
the bounded normalized log dimension and $\lambda D<2\sqrt r$.
Each sample array, including all branches, is a single block.
The row count depends on the fixed clipped expression, independently
of the dimensions of the blocks. In M, (13.2), each of two volumes
uses the difference of at most two row volumes with multipliers
at most $q_*$ and common determinant corrections. Thus errors at
most $\tau R/P$ from the common targets give a difference at most
$8q_*\tau$ in the scaled tail integrals at each retained threshold,
after multiplying by $P/R$. With mesh radius $\rho_k$ on $[-L,L]$
the supremum of the difference is at most $8q_*\tau+2\rho_k$ by
the two Lipschitz bounds. Here $\rho_k\to0$ by the growing prefixes.

For a law supported on $[-L,L]$ with tail integral
$C(t)=\mathbf E(Z-t)_+$, its second moment is
$L^2-2LC(-L)+2\int_{-L}^L C(t)\,dt$. The squared test distance
is twice this moment. Consequently the two test distances differ
by at most $\sqrt{12L(8q_*\tau+2\rho_k)}$. Passing from the middle
window to the desired distance in each packet costs at most
$(5\sqrt2+2)\xi+o(1)$ by M, Sections 12 and 14.4. The factor
$\sqrt2$ uses monotonicity of the two directional errors on
opposite halves of the windows, so no factor growing with $P$
remains.

Write $x_i$ for the two centered disk values and $\mathcal L_i$
for the lengths of the corresponding quotient, $i=1,2$. With
$d_i$ the distance to its reading at time $u$ and $L_Q$ the
normalized log cardinality of the quotient, M, Section 10.2a, gives
\[
 0\le\mathcal L_i+\frac{d_i^2-u^2L_Q}{2u}
     \le\frac{d(x_i,c_0)^2}{2u}.
\]
The caps give $d(x_i,c_0)\le C_3$, and
$d_i\le C_3+u\sqrt{L_Q}$ with the same $L_Q$ on both sides.
Thus for $u\ge1$ sufficiently large
\[
 |\mathcal L_1-\mathcal L_2|
 \le \frac{C_3^2}{u}
   +(C_3+\sqrt{L_Q})\left(2(5\sqrt2+2)\xi+
              \sqrt{12L(8q_*\tau+2\rho_k)}+o(1)\right).
\]
The caps and $L_Q$ are bounded independently of $u,\xi$.
The $o(1)$ is at fixed $u,\xi$ for the selected realizations,
after the cloud limit. The disk values were fixed before those
realizations. First pass to the macroscopic limit, then let
$\xi\downarrow0$ and finally $u\to\infty$. Subtracting the
quotient lengths for each residue and dividing by the common
cap width proves both size equalities.
\end{proof}

\end{document}